\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{newtxtext.sty}{%
  \IfFileExists{newtxmath.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}%
}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{fancyhdr,xcolor,booktabs,tikz,mathtools}
\definecolor{ink}{HTML}{182F45}
\definecolor{link}{HTML}{145855}
\usepackage[unicode,colorlinks=true,citecolor=link,urlcolor=link,linkcolor=link,
  pdfsubject={Quadratic strata and mod-Poisson convergence. Source edition C2.},
  pdfauthor={Chengdong Zhao},pdftitle={Cylinder counts and singular leaves in quadratic strata}]{hyperref}
\renewcommand{\subsectionmark}[1]{}
\allowdisplaybreaks[1]
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\W}{W_{\mathrm{full}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\PP}{\mathbb P}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-12mm}\bfseries Cylinder counts and singular leaves\\ in quadratic strata}
\author{Promoted by Chengdong Zhao\\[1pt]\small Generated by GPT-6.3 Astra}
\date{\vspace{-4mm}}
\begin{document}
\maketitle
\vspace{-6mm}
\begin{abstract}
We study horizontal cylinders on square-tiled surfaces in strata
of non-square quadratic differentials. We first let the tile bound
tend to infinity and then let the genus grow. For zeros of either
parity and a subpolynomial number of simple poles, the cylinder
count satisfies a uniform mod-Poisson law on non-hyperelliptic
components. On the full stratum, with probability tending to one,
all singularities lie on one horizontal and one vertical singular
leaf. This extends the odd-order case of Zhang and Zhao and proves
the cylinder conjecture of Delecroix, Goujard, Zograf and Zorich
and both assertions of the conjecture of Duryev, Goujard and Yakovlev.

Using the diagram estimates of the companion paper on volumes, we
expand the normalized generating function to every fixed order on
compact discs. The same pairing polynomials give both
the first correction and an additive estimate for the probability of several
horizontal singular leaves. For strata of dimension $D$, we estimate the total
variation distance from a weighted permutation law with relative
error $O((\log D)^{-1/2})$, even when the linear term tends to zero.
\end{abstract}

\section{Introduction}
The horizontal saddle connections of a square-tiled surface form
a graph on its singularities. Its complement consists of $K$ maximal
open cylinders. Typically, in large genus the graph is connected
and $K$ is about half the logarithm of the dimension of the stratum.

Let $\mu=(d_1,\ldots,d_\ell)$, where $d_i\in\{-1,1,2,\ldots\}$
and $\sum_i d_i=4g-4$. We consider non-square quadratic
differentials without regular marked points. Let $\C$ be a
non-hyperelliptic connected component of the unlabelled stratum
$\mathcal Q_g(\mu)$. Write
\[
 D=\dim_{\mathbb C}\C=2g-2+\ell,\qquad n=2D,\qquad
 p=\#\{i:d_i=-1\}.
\]
At fixed signature we count isomorphism classes with at most $N$
tiles and let $N\to\infty$. For each event $E$ considered below,
$\PP_\C(E)$ denotes the limit of its cutoff probabilities. We write
$P_\C(t)=\E_\C t^K$ for the generating function of the limiting law of $K$. We take one
grid direction as horizontal and count each cylinder once, regardless
of height. We let $g$ grow only after this limit.

A horizontal singular leaf is a connected component of the graph
above. Let $B_h$ be the event that this graph is disconnected,
and define $B_v$ in the same way for the vertical direction.

\begin{theorem}\label{th:limit}
At fixed signature the limiting law of $K$ exists. It is unchanged
by reciprocal automorphism weights or by passage to a connected
fully labelled lift of $\C$. Fix $P_0(g)\ge1$ with $\log P_0(g)=o(\log g)$.
For each fixed $1<r<2$, uniformly for $p\le P_0(g)$, zeros of
either parity and $|t|\le r$, as $g\to\infty$,
\begin{equation}\label{law}
 P_\C(t)=D^{(t-1)/2}\frac{\sqrt\pi}{\Gamma(t/2)}
 \left(1+O_r\left(\frac{(1+p)^2}{D}\right)\right).
\end{equation}
At $t=0$ we cancel the common factor $t$. On $\C$, its connected
labelled lifts and the full stratum, under either counting convention,
$\PP(B_h\cup B_v)$ has a fixed-signature limit. In the same range,
\begin{equation}\label{leaf}
 \PP(B_h\cup B_v)\ll(1+p)^2/D.
\end{equation}
\end{theorem}

Delecroix, Goujard, Zograf and Zorich
\cite[Theorems~1.4(a) and~1.12]{DGZZ22} treated the holomorphic
principal stratum. With $p=0$, \eqref{law} proves their Conjecture~2
in \cite[\S6.2]{DGZZ22}. The parameter is $\frac12\log D$ and one
may take the open disc $|t|<2$. For bounded $p$, \eqref{leaf}
on the full stratum and \eqref{law} on the non-hyperelliptic
components give the two parts of \cite[Conjecture~8.1]{DGY}.
Zhang and Zhao \cite[Theorem~1.3]{ZZ} proved both estimates for the
odd orders singled out in \cite[Remark~8.1]{DGY}, with the same
disc and a bounded number of poles. Our argument also covers
even zeros and mixtures of the two parities.

We use the normalization of \cite[Conjecture~2]{DGZZ22}.
The prefactor $L(t)=2t/(\sqrt\pi\,\Gamma(1+t/2))$ in their
Theorem~5.1 gives
\[
 \frac{L(t)}{L(1)}
 =\frac{t\Gamma(3/2)}{\Gamma(1+t/2)}
 =\frac{\sqrt\pi}{\Gamma(t/2)} .
\]
In (1.16) of arXiv:2007.04740v2 the denominator below
$t\Gamma(3/2)$ is printed as $\Gamma(t/2)$, which would give
$1/2$ at $t=1$. Throughout, we use the entire reciprocal gamma function.

\subsection{The first corrections}
Write $N_s$ for the number of zeros of order $s>0$ and set
$x_s=N_s/D$. Give $p$ weight one, $x_s$ weight $s$ and $t$ weight
zero. In formulas involving only the first two densities we write
$x=x_1$, $y=x_2$. Put
\[
 u=t-1,\qquad Z=\zeta(2),\qquad G(t)=\frac{\sqrt\pi}{\Gamma(t/2)},
 \qquad M_D(t)=D^{-u/2}P_\C(t).
\]
Here $\mathbf x=(x_s)_{s\ge1}$. The subscript in $M_D$ suppresses the signature. Powers of $D$ use the real
logarithm.

\begin{theorem}\label{th:expansion}
There are polynomials $C_j(t,p,x_1,\ldots,x_{2j})$ of weight at most
$2j$ such that, for every fixed $T\ge2$ and integer $J\ge0$,
uniformly for $|t|\le T$ in the pole range of \eqref{law},
\begin{equation}\label{add}
 M_D(t)=G(t)\left(1+\sum_{j=1}^J\frac{C_j(t,p,\mathbf x)}{D^j}\right)
       +O_{T,J}\left(\frac{(1+p)^{2J+2}}{D^{J+1}}\right).
\end{equation}
The error is additive at the zeros of $G$.
The polynomials are independent of $T$, $J$ and $P_0$.
They are uniquely determined by requiring the expansion for every
fixed nonnegative integral pole count. In particular $C_j(1,p,\mathbf x)=0$
for $j\ge1$, as follows by the same uniqueness argument applied
at $t=1$, where $M_D(1)=G(1)=1$. The first polynomial is
\begin{equation}\label{first}
\begin{aligned}
 C_1(t,p,x,y)
 &=\frac{p^2-5p+4-Z}{4}u-\frac{u^2}8+\frac34(p-2)xu^2\\
 &\quad+\frac y4\big(u+2u^3+2(Z-1)tu\big)
 +\frac{x^2}{16}\big(3u+12u^3+9Ztu\big).
\end{aligned}
\end{equation}
\end{theorem}

The same two densities occur in the probability of several leaves.
At the precision of the next theorem a small component contributes
in four cases. It consists of two poles, a simple
zero and a pole, a double zero, or two simple zeros.
For integers $0\le b\le D$ write $\mathcal D_b=\prod_{i=1}^b(n-2i+1)$,
with $\mathcal D_0=1$. A uniform matching contains any prescribed
set of $b$ disjoint pairs with probability $1/\mathcal D_b$.

\begin{theorem}\label{th:orbits}
For each counting law in \eqref{leaf}, the horizontal
probability $q_h=\PP(B_h)$ satisfies, uniformly in the same range,
\begin{equation}\label{small}
 q_h=\frac{\binom p2}{\mathcal D_1}
 +\frac{3pN_1+(1+2Z)N_2}{\mathcal D_2}
 +\frac{(15+9Z)\binom{N_1}2}{\mathcal D_3}
 +O\left(\frac{(1+p)^2}{n^{1+1/100}}\right).
\end{equation}
In the fixed-signature limit on $\C$ or on any one of its
connected labelled lifts, the probability of $B_h\cup B_v$
is exactly $2q_h-q_h^2$.
\end{theorem}
For a mixture of components the formula has a variance correction,
given at the end of Section~\ref{sec:restore}.

For example, in the holomorphic principal stratum the horizontal
probability is asymptotic to $(10+\pi^2)/(24D)$. If $p\to\infty$,
then $q_h\sim p^2/(4D)$ and $\PP(B_h\cup B_v)\sim p^2/(2D)$.
The error in \eqref{small} is additive. In sparse families the
displayed terms may be smaller than the error scale. In the next two examples $g$ is sufficiently large.
On $\mathcal Q_g(2,4g-6)$ the sum in
\eqref{small} is $(1+2Z)/\mathcal D_2$, of order $n^{-2}$.
On $\mathcal Q_g(4,4g-8)$ it vanishes. Neither observation
determines the order of $q_h$ from \eqref{small} alone.
If the only singularities are two odd-order zeros, a horizontal
saddle connection must join them, since a loop uses two germs.
Thus $q_h=0$ exactly. Poles change the conclusion. On
$\mathcal Q_g(1,4g-3,-1^2)$, \eqref{small} gives $q_h\sim 1/n$.
Section~\ref{sec:measure} gives a diagram in which the zeros lie
on different singular leaves.

For bounded $p$, the total variation distance from the permutation
law of Section~\ref{sec:distance} has order $1/(D\sqrt{\log D})$
when the linear coefficient of the difference stays away from zero.
It can fall to order $1/(D\log D)$ for exactly four combinations
of $p$ and the parity of $D$. These are $(p,D\bmod 2)=(1,0),(4,0),(2,1),(3,1)$.
In each case cancellation can be approached but never attained by
a finite signature. Theorem~\ref{th:distance} gives the distance
with relative error $O((\log D)^{-1/2})$ throughout this transition.

\subsection{The two uses of a local pairing}
In a uniform matching of the $n$ horizontal germs, two given
simple poles are paired with probability $1/(n-1)$. When paired,
they form a connected component of the graph.
This accounts for the first term of \eqref{small}. In the
calculation of \eqref{first} the same pair gives a factor $t-1$.
The term $t$ retains a boundary cycle and pairs it to the outside.
The term $-1$ omits it. Section~\ref{sec:local} expresses these
two counts as evaluations of a single polynomial.

We use the diagram estimates of \cite{A}. Local equations are
numbered (C.$j$). An unqualified reference $(i.j)$ refers to \cite{A}.
The cycle index uses $t$ for cylinders and $z$ for letters.
Putting $t=1$ removes the cylinder weight. Setting $z=1$ evaluates
a multiplier after the unmarked rows have been factored out.

Section~\ref{sec:measure} gives the counting measure.
Section~\ref{sec:complex} proves \eqref{law} and \eqref{add}
using the estimates through \cite[\S12.1]{A}.
Section~\ref{sec:orbits} proves \eqref{leaf} using only \cite[\S\S2--8]{A}.
Sections~\ref{sec:local} and~\ref{sec:first} derive \eqref{first}
using the traces in \cite[\S\S12.2--13.1]{A}, without area estimates.
Section~\ref{sec:distance} compares the two laws.
Section~\ref{sec:restore} proves \eqref{small}, and
Section~\ref{sec:zeros} locates zeros of $P_\C$ near negative even integers.
\section{The measure at fixed signature}\label{sec:measure}
Take tiles of side $1/2$, with the horizontal direction specified.
By \cite[\S2.2]{A} these tilings correspond to integral periods on
the anti-invariant integral relative cycles of the orientation cover.
Equivalently, all relative periods upstairs lie in
$\tfrac12(\mathbb Z+\mathrm i\mathbb Z)$ when the relative set includes
the preimages of \emph{all} singularities, including simple poles.
The equivalence also holds for an unramified cover.
At a singularity of order $d_i$ there are $d_i+2$ outgoing horizontal germs.
Their positive cyclic orders define a permutation $\sigma$ on $n$
letters with labelled cycles. A perfect matching $\alpha$ of the
letters gives the saddle connections. The boundary words are
the cycles of $\beta=\sigma\alpha$. They occur in even number,
since $\operatorname{sgn}\beta=(-1)^{n-\ell+D}=1$ and $n$ is even.
A second matching $\varpi$ pairs the words. Each pair, called a
row, prescribes a cylinder. Thus $2K$ is the number of cycles of
$\beta$. Word length counts letters, while perimeter sums metric lengths.

The row graph has a vertex for each row and an edge for each pair
of $\alpha$, joining the rows of its two letters. The diagram is
admissible if this graph is connected, the $K$ equations of equal
perimeters have rank $K$, and they have a strictly positive solution
\cite[Lemma~2.1]{A}. These are precisely the diagrams of connected
non-square surfaces. Rank and positivity imply $1\le K<D$.
Let $\E_\alpha$ denote the uniform mean over the $(n-1)!!$
matchings, and sum over $\varpi$ without normalization. Put
\[
 Z_\sigma(t)=\E_\alpha\sum_\varpi t^K\W,\qquad
 \W=\tfrac12 I(\sigma,\alpha,\varpi)
\]
as in (2.3) and (2.7). The weight vanishes on inadmissible diagrams.
A connected labelled lift $\widetilde\C$ defines $Z_{\widetilde\C}(t)$ by restriction. Indeed a
diagram stays in one component as the lengths vary in the convex
positive cone, the heights in the positive orthant and the twists as
fractions of their widths in a torus. The gluing varies continuously
on this connected parameter space.

\lead{Two zeros and two poles}
For $g\ge2$ take the rotation cycles
\[
 (a\,b\,c),\quad (e),\quad
 (A\,B\,C\,u_1v_1w_1x_1\cdots u_{g-1}v_{g-1}w_{g-1}x_{g-1}),
 \quad(f).
\]
Match $ab,ce,AB,Cf$ and $u_iw_i,v_ix_i$ for each $i$.
The cycles of $\sigma\alpha$ are
\[
 (b),\quad (B),\quad(a\,c\,e),\quad
 (A\,C\,f\,u_1x_1w_1v_1\cdots u_{g-1}x_{g-1}w_{g-1}v_{g-1}).
\]
Pair the singletons and pair the other two cycles. The two
perimeter equations in the indicated edge order have matrix
\[
 \begin{pmatrix}
 1&0&-1&0&0&\cdots&0\\
 1&2&-1&-2&-2&\cdots&-2
 \end{pmatrix}.
\]
The first two columns have determinant two. Give $ce$ length $2g-1$ and all other
edges length one. Both equations hold, and $ab$ joins the rows.
\cite[Lemma~2.1]{A} gives a connected non-square surface of
positive diagram weight. Its horizontal graph consists of two
components, each containing one zero and one pole.

\subsection{Counting up to a bound on the number of tiles}
For a fixed $k$, let $a_m$ be the sum of $1/|\Aut S|$ over surfaces
in $\widetilde\C$ with $m$ tiles and $K=k$, with automorphisms
preserving the labels. The independent rotations of the germ labels
at the vertices form a group of order $\prod_i(d_i+2)$. Dividing the
count of metric data by this order gives the reciprocal stabilizer
weights. Each diagram has limiting exponential weight $I=2\W$
by the Riemann sums preceding (2.6) in \cite[Proposition~2.2]{A}.
Thus, as $s\downarrow0$,
\[
 s^D\sum_{m\ge1}a_m e^{-sm}\longrightarrow
 c_k=\frac{2(2D-1)!!}{\prod_i(d_i+2)}[t^k]Z_{\widetilde\C}(t).
\]
For every integer $j\ge0$ the $j$th moment on $[0,1]$ of the measure
$N^{-D}\sum_m a_m e^{-m/N}\delta_{\exp(-m/N)}$ tends to $c_k/(j+1)^D$.
These are the moments of $c_k(-\log x)^{D-1}\,dx/\Gamma(D)$.
Polynomial approximation and bounded total mass give weak convergence.
The bounded function $x^{-1}\one_{[e^{-1},1]}(x)$, extended by zero
at zero, is continuous except at a point of zero limiting mass. Its
integral gives
\[
 N^{-D}\sum_{m\le N}a_m\longrightarrow c_k/\Gamma(D+1).
\]
Summing over $k$ gives a positive denominator by (2.5) on
$\widetilde\C$. Consequently the limiting probability generating
function is $Z_{\widetilde\C}(t)/Z_{\widetilde\C}(1)$. The same
argument applies to any union of horizontal diagrams, in particular
to $B_h$. There are only finitely many diagrams at fixed signature.
\lead{Labels and ordinary counting}
Let $\mathcal L$ be the group permuting labels of equal order. It
acts transitively on the connected lifts of $\C$. Indeed each orbit
of lifts gives an open and closed subset of the quotient. For an
unlabelled surface $S$, its group $G=\Aut S$ acts on the
$|\mathcal L|$ labellings. The orbits are the labelled isomorphism
classes above $S$, and
\[
 \sum_{[\lambda]}\frac{1}{|G_\lambda|}
 =\frac{1}{|G|}\sum_{[\lambda]}|G\lambda|
 =\frac{|\mathcal L|}{|G|}.
\]
All connected lifts have equal total weight and equal weight on
each relabelling-invariant event, including $K=k$ and $B_h$.
Consequently their weighted laws agree with the unlabelled weighted
law at every cutoff with positive denominator.

For ordinary counting we work separately on each connected component,
labelled or unlabelled. In a connected finite quotient period chart
the generic stabilizer is the kernel of the chart action. Every
group element outside the kernel fixes a proper analytic subset.
Overlapping charts give the same generic order, by choosing a point
outside both exceptional sets. Denote this order on the component
by $b$. It may exceed one.

On compact subsets the exceptional locus has scaled weighted count
tending to zero by the chart Riemann sums for (2.5). Indeed one
can cover the compact set by finitely many relatively compact
subcharts and majorize their closed exceptional sets by continuous
cutoffs of arbitrarily small integral. Dilations preserve stabilizers.
The tightness estimates for (2.5) extend the bound to the full
exponential sum, and $e^{-m/N}\ge e^{-1}$ for $m\le N$ gives an
exceptional weighted count of $o(N^D)$. An automorphism fixing
a horizontal germ fixes an initial segment pointwise and is the
identity. Hence $|\Aut S|\le n$, also without labels. The ordinary
count of any event is therefore $b$ times its weighted count
plus $o(N^D)$, uniformly in the event at this fixed signature.
This proves equality of the limiting laws on each component.
In a mixture, the component proportions can depend on the convention.

\lead{Removing the hyperelliptic part}
Let $P_{\rm all}(t)=Z_\sigma(t)/Z_\sigma(1)$, the full weighted law.
For $g\ge5$, \cite[Theorem~1.1]{Lan} gives a unique non-hyperelliptic
component. The only other possible component is hyperelliptic.
Its fraction $\epsilon$ of total labelled volume is also its
limiting weighted probability by (2.5), the cutoff calculation
and the labelling identity above. If present, it has at most four
singularities, so $2g\le D\le2g+2$. By \cite[Lemma~8.1 and its proof]{A},
$\epsilon\ll g^4(2\pi)^D/(16^g D!)$. Thus for each fixed $T\ge2$,
the mixture formula and $K<D$ give
\[
 \sup_{|t|\le T}|P_\C(t)-P_{\rm all}(t)|\le 2T^D\epsilon
 =O_A(D^{-A})\quad\text{for every fixed } A>0.
\]
This also absorbs the factor $|D^{(1-t)/2}|\le D^{(1+T)/2}$. We may now
work with the full stratum.

\subsection{Perimeter densities}
Let $A$ be the matrix of perimeter differences in the edge lengths
$\ell_e$, and $w_i$ the common perimeter in row $i$. For an admissible diagram (2.3) reads
\[
 \W=\int_{\ell>0}\delta(A\ell)e^{-\sum_e\ell_e}
             \prod_i g_0(w_i)\dd\ell,\qquad
 g_0(s)=\frac{s}{1-e^{-s}} .
\]
Here $\delta(A\ell)\dd\ell$ is Euclidean measure on $\ker A$
divided by $\sqrt{\det(AA^{\mathsf T})}$. Equivalently, solving for
pivot variables divides by the absolute determinant of the pivot
matrix. The lattice index two is included in $I$.
For independent exponential lengths at the two ends of each edge,
a row with $a,b$ letters contributes
\[
 U(a,b)=\frac{\Gamma(a+b)(\zeta(a+b)-1)}{\Gamma(a)\Gamma(b)} .
\]
This follows by integrating the two gamma densities against $g_0$.
Use $U_i$ for this factor in row $i$ and $\mathcal U=\prod_i U_i$ when
the argument is a diagram. In a uniform permutation the cycle
index gives a divisor $ab$ for the two words. Hence (3.4)--(3.5) give
\[
 F(z)=\exp\left(\frac12\sum_{a,b\ge1}
 \frac{U(a,b)}{ab}z^{a+b}\right)=\frac{\sqrt{\Gamma(2-2z)}}{\Gamma(2-z)},
 \qquad F_N(t)=[z^N]F(z)^t .
\]
The logarithm of $F$ is the series in the exponential,
with value zero at the origin. Write $F_N=F_N(1)$. If a specified word of perimeter $s$ is paired
with an unrestricted word, only one divisor remains. Its sum is
\begin{equation}\label{partner}
 \Psi_z(s)=g_0(s)e^{-s}\sum_{l\ge1}\frac{z^ls^{l-1}}{l!}
          =\frac{e^{zs}-1}{e^s-1},\qquad \Psi_1(s)=1 .
\end{equation}

\section{The expansion on compact discs}\label{sec:complex}
In $|t|<2$ we need a relative error even when $\Re t<0$.
On larger discs we seek the additive estimate \eqref{add}.
A termwise absolute estimate would replace $n^{\Re t/2}$ by
$n^{|t|/2}$. We use absolute values only to discard two tails,
then keep $t$ in the cycle index until coefficient extraction.

\subsection{Truncation}
Fix $T\ge2$. Write $m_i$ for the number of letters on row $i$
and $\Delta_i$ for the difference of its two word lengths. Set
\[
 L=1+\log n+p,\quad K_0=L^{100},\quad \Lambda=L^{104},\quad
 R=L^{106},\quad H=n^{1/40}.
\]
Since $\ell\le4g-4+2p$, we have $n\asymp g$ and $L=n^{o(1)}$
in the stated pole range. Our $\Lambda$ is $\tau$ in \cite{A}.
A row is short if $m_i\le H$. A cycle is short if its own length is
at most $H$. For unions $U,V$ of cycles of $\beta$ let $N(U,V)$
count letters of $U$ whose mates lie in $V$. This counts each edge
inside $U$ twice in $N(U,U)$. On a typical diagram $K\le K_0$,
$\Delta_i^2\le \Lambda m_i$ on every row and, simultaneously,
\[
 \big|N(U,V)-|U|\,|V|/n\big|
 \le C\left(\sqrt{\Lambda |U||V|/n}+\Lambda\right)
\]
with the constant of (5.1). These are the conditions in (5.9).

Fix a nonnegative integer $h$ and take $n>2h$. For any permutation
with paired cycles, use the perimeter integral of
Section~\ref{sec:measure} to define $W(B)$ as in \cite[\S9.2]{A}
with a set $B$ of disjoint pairs of letters. Each pair in $B$ shares
one rate-one exponential variable. The remaining letters
receive separate exponential variables and count as free ends.
Use all rows as vertices and only the pairs of $B$ as edges.
If any component has no free end, set $W(B)=0$ before imposing any
equations. Otherwise the equations are independent, since a
linear relation vanishes at each free end and propagates along
edges. A slice with no strictly positive point has weight zero.
In particular $W(\varnothing)=\mathcal U$. Write
\[
 \nabla_\A W=\sum_{B\subseteq\A}(-1)^{|\A|-|B|}W(B),\qquad
 S_h=\sum_{\substack{\A\subseteq\alpha\\|\A|\le h}}\nabla_\A W .
\]
The auxiliary rule gives $W(\alpha)=0$ on a nonempty diagram.
Only proper subsets of $\alpha$ occur in $S_h$, since $h<n/2$.
The geometric weight $\W$ uses the original admissibility conditions.
In each difference the boundary permutation, the row pairing and
$K$ stay fixed. We prove the following weighted
form of \cite[Proposition~9.2]{A}.
\begin{equation}\label{trunc}
 \E_\alpha\sum_\varpi T^K|\W-S_h|=O_{T,h}(n^{T/2-1-(h+1)/200}).
\end{equation}

\lead{Atypical diagrams}
\cite[Lemma~5.4]{A} at $u=T$ handles $\W$. For $S_h$ the weight $T^K$ multiplies
the constant per row in (9.4) by $T$. Under either the matching law or the
uniform permutation law, the bound following (9.4) for $K>K_0$ becomes
\[
 n^{O_h(1)}\sum_{K>K_0}
 \left(\frac{C_T L}{K^{1/10}}\right)^K=O_A(n^{-A})
\]
for every fixed $A$, since $K_0=L^{100}$. For $K\le K_0$ under the matching law, the factor
$T^{K_0}$ is absorbed by $\exp(O_{T,h}(L^{101}))$ in the balance and
discrepancy estimates, against $\exp(-c L^{104})$. The same cost is
harmless in (9.8) and the Fourier errors of \cite[Lemma~9.3]{A}.

\lead{Typical diagrams}
Use the interpolation polynomial $\mathcal T(y)$ in (9.15).
For $\mathcal E$ the full set of edges it can be written as
\[
 \mathcal T(y)=\sum_{B\subseteq\mathcal E}
 y^{|B|}(1-y)^{D-|B|}\widetilde W(B),
\]
where $\widetilde W$ restricts every length $x_f$ used on a short
row to $x_f\le R$. On long rows we replace $g_0(w_i)$ by $w_i$
and use the shifted Fourier integral (9.11) on $\|\xi\|\le L^{110}$.
Here $\xi_i$ is dual to the signed perimeter difference divided
by $\sqrt{m_i}$, as in \cite[\S9.6]{A}.
Expanding the binomial shows that the Taylor polynomial
through degree $h$, evaluated at one, gives $S_h$ with
$\widetilde W$ in place of $W$. At one the full polynomial gives
$\widetilde W(\mathcal E)$. By (9.8) and \cite[Lemma~9.3]{A},
$\widetilde W(B)$ approximates $W(B)$ for $|B|\le h$, and
$\widetilde W(\mathcal E)$ approximates $\W$. The combined error,
even after summing and weighting by $T^K$, is smaller than every
fixed inverse power of $n$ as above.

On $|y|=\rho_n=n^{1/200}$, the bound following (9.15) gives
$|\mathcal T(y)|\le C V_0(1+2\rho_n)^{s_{\rm ss}}$. Cauchy's
estimate bounds the remainder at one by this majorant times
$2\rho_n^{-h-1}$ for large $n$. To form $V_0$ start with
$\prod_i U_i$ and replace
$U_i$ by $C_0m_i$ on each short row incident to an edge between
short rows, with $C_0$ as in \cite[Section~9]{A}.
Here $s_{\rm ss}$ counts edges between short rows and $t_0$
counts edges between short cycles, so $s_{\rm ss}\le t_0$. On $t_0=0$
our majorant has $V_0=\prod_i U_i$ and $(1+2\rho_n)^{s_{\rm ss}}=1$.
Keeping $K\le K_0$, drop the other restrictions by positivity.
For large $n$, $2K_0\le n^{1/200}$ and $p\le n^{1/30}$. Hence
\cite[Lemma~4.1]{A} bounds the probability of each remaining type
$\lambda$ by $3/z_\lambda$, where
$z_\lambda=\prod_j j^{r_j}r_j!$ for $r_j$ parts of size $j$.
We can now sum over all paired types. By (3.7)--(3.8), this part
of the weighted expectation of $V_0(1+2\rho_n)^{s_{\rm ss}}$ is
at most $3F_n(T)=O_T(n^{T/2-1})$. If $t_0\ge1$, then
$(1+2\rho_n)^{s_{\rm ss}}\le n^{t_0/100}$ for large $n$. Equation (7.3)
at $u=T$, $v=1$ bounds this part by $O_T(n^{T/2-1-1/8})$. This proves
\eqref{trunc}.

\lead{Character tail}
At a given order $q\le h$ the sum over all sets $\A$ of $q$ pairs
is invariant under simultaneous relabelling. We may therefore
replace $\sigma$ by an independent uniform conjugate \emph{before}
fixing $\A$. Write $\alpha_\A$ for the product of the prescribed
transpositions and $\alpha'$ for a uniform matching of the remaining
letters. Conditional on $\A\subseteq\alpha$, the density of $\beta$
relative to the uniform permutation law is, by (10.1),
\[
 \sum_{\lambda\vdash n}\chi^\lambda(\sigma)
   \E_{\alpha'}\chi^\lambda(\beta\alpha_\A\alpha').
\]
The event $\A\subseteq\alpha$ has probability $1/\mathcal D_q$.
This factor multiplies the conditional integral, and the density
is held fixed in every summand of $\nabla_\A W$.
Use (10.2) at each fixed $K\le K_0$ and multiply by $t^K$.
The identity persists because $K$ depends only on the cycle type
of $\beta$ whenever its cycles are paired. Under the
uniform permutation law the sum of the absolute majorants in (9.4)
over all placements with $q\le h$ prescribed edges has weighted cost
$O_{T,h}(n^{3h+C_T})$. Indeed the row sum of size $m$ is at most $C_T'/m$
after absorbing $T$, and the exponential of the harmonic sum
is polynomial. Given $B_1>0$, apply \cite[Lemma~10.1]{A} with
exponent greater than $3h+C_T+B_1$ and fix the resulting depth cutoff. The discarded shapes cost $O_{T,h,B_1}(n^{-B_1})$.
Every retained test has only polynomial cost, so the preceding large-$K$
tail allows us to drop $K\le K_0$ term by term under the uniform law.
Each paired permutation has even sign. Moreover
$\operatorname{sgn}(\beta\alpha_\A\alpha')=(-1)^D=\operatorname{sgn}\sigma$.
Transposing a shape thus multiplies the product of characters
by one. For large $n$ the retained shapes near the first row and
those near the first column are disjoint, giving a factor two.

\subsection{The analytic factor}
For bounded depth $d=n-\lambda_1$ after possible transposition,
\cite[Lemma~10.2]{A} expresses the conditional character as a
finite linear combination of test products $Q$. Their factors
are the counts $r_j(\beta)$ of $j$-cycles and indicators
$\one_{\beta^l(a)=b}$, where $a,b$ are among the $2q$ specified
letters, called names. Both indices $j,l$ are bounded in terms of
$d,q$.
For each product, with a fixed pairing of the names, we claim
the following weighted version of \cite[Proposition~11.1]{A}.
\[
 \E_0\sum_\varpi t^K
 \sum_{\text{injective placements}}Q\,\nabla_{\A}W
    =[z^n]F(z)^t H_Q(z,t).
\]
Here $H_Q$ is polynomial in $t$ with coefficients analytic on a
common disc $|z|<1+\eta$ for our finite list, and $\E_0$ is the
mean over uniform permutations. In this size series we allow both
even and odd sizes, with no contribution from permutations having
an odd number of cycles. Expand powers of $r_j(\beta)$ in falling
factorials, thereby distinguishing ordered lists of distinct
cycles of length $j$. These cycles can also carry names.
For a fixed placement pattern let $K_*$ count rows carrying names
or distinguished cycles. Choosing their locations gives
\[
 \frac{\binom K{K_*}t^K}{2^K K!}
 =\frac{t^{K_*}}{2^{K_*}K_*!}
  \frac{t^{K-K_*}}{2^{K-K_*}(K-K_*)!}.
\]
The remaining rows sum to $F(z)^t$ by (3.7). The bounded number
$K_*$ contributes $t^{K_*}$, unchanged when the subset of shared
pairs varies.

For completeness, consider the cancellation of the possible poles
in this argument. On each word carrying names, fix a starting name.
Its positions cancel the rotation divisor. Record the cyclic order
of names and each intervening gap up to a bound exceeding all test
exponents and distinguished cycle lengths. For longer gaps record
only that the bound is exceeded. These finite data determine the
tests and whether each side contains an unnamed letter.
For a row with $\ell_i$ unbounded gaps, a pole is possible only if
each side has such a gap or is unrestricted without names.
Both sides then contain unnamed letters. The possibly singular
part in (11.4) is a sum of terms
\[
 c(z)\exp\big((1-z)\textstyle\sum_{a} x_a\big)
 (1-z)^{-l-1}\prod_{a}x_a^{e_a},
 \qquad l+\sum_a e_a\le\ell_i-1 .
\]
The $x_a$ here are the \emph{individual} named lengths on that
row. The degree of its coefficient at $(1-z)^{j_i}$ is at most
$\ell_i+j_i$. Choose the rows supplying these parts in a product.
The remaining factors are holomorphic. A negative total Laurent
power requires $\sum_i j_i<0$ on the chosen rows, so each
monomial uses fewer than $\sum_i\ell_i$ lengths there.
Each unbounded gap follows a distinct name, so some
name is omitted on a row with a free unnamed end. Choose the first
such name in a fixed ordering before making any identifications.
Toggling its pair in $B$ preserves the closed-component criterion.
Indeed, the partner is free when separate and meets the row
with the free unnamed end when shared. In (11.4) the perimeter
integral was extended down to zero. All corrections from the
original lower limit belong to the holomorphic remainder.
Thus no remaining inequality on this term depends on the omitted
length. The unused independent exponential integrates to one. If the
remaining constraints have matrix $C$, the two matrices before
and after sharing are $(0,C)$ and $C$, with equal Gram determinants.
The test and $t^{K_*}$ agree while the signs are opposite.
On $|1-z|=1/8$ the bound (11.5) for the regular parts and the
same bound for (11.4) give at most a polynomial times
$\exp(3\sum_a x_a/8)$ in the product. Every independent variable
occurs at most twice. Including its density leaves decay at least
$\exp(-x/4)$, integrable on every remaining positive linear slice.
The pole order is at most $\sum_i\ell_i\le2q$, so Cauchy's formula
after multiplication by $(1-z)^{2q}$ justifies extracting the
Laurent coefficients under the integral. This proves the cancellation
coefficient by coefficient in $t$. On compact subsets of $\Re z<1$
the row integrals obtained after summing the gap series converge
locally uniformly by the bounds in the proof of
\cite[Proposition~11.1]{A}. Together these domains cover
$|z|<1+1/256$, since $|1-z|^2\le |z|^2-1$ when $\Re z\ge1$.

\subsection{Coefficient extraction}
\lead{Transfer}
Put $a=t/2$. After multiplication by $n^{1-a}$ the cost of
truncating the differences and characters above
is bounded by a constant times
\[
 n^{T-(h+1)/200}+n^{1+T/2-B_1}.
\]
The first exponent allows for $\Re t=-T$, where the scaling
factor can reach $n^{1+T/2}$.
Take $h=\lceil200(T+J+1)\rceil$ and $B_1>J+2+T/2$, with the depth
cutoff increased to at least $6J$. Both errors are $O_{T,J}(n^{-J-1})$.

In (3.7) write $F(z)^t=(1-z)^{-a}e^{tB(z)}$. Since
$B(1)=-\tfrac12\log 2$, for every retained test we have
\[
 e^{tB(z)}H_Q(z,t)
 =2^{-a}\sum_{i=0}^J h_{Q,i}(t)(1-z)^i+(1-z)^{J+1}R_Q(z,t).
\]
The $h_{Q,i}$ are polynomials, with $h_{Q,0}(t)=H_Q(1,t)$.
On a common closed disc of radius greater than one the remainders
are analytic and bounded uniformly for $|t|\le T$. For each $i$ and
all sufficiently large $n$ the exact identity
\[
 n^{1-a}[z^n](1-z)^{i-a}
 =\frac{\prod_{k=1}^i(a-k)}{\Gamma(a)}
   n^{-i}\frac{\Gamma(n+a-i)}{\Gamma(n+1)n^{a-i-1}}
\]
holds by continuation, with the empty product equal to one.
The gamma quotient on the right has the uniform Stirling expansion in powers of
$n^{-1}$ with polynomial coefficients in $a-i$ and constant term one.
For the remainder take $i=J+1$ and convolve with the coefficients
of $R_Q$. At indices of $R_Q$ up to $n/2$, the other index is
comparable with $n$, giving a total $O_{T,J}(n^{-J-1})$ after
rescaling. The remaining indices give exponential decay since the
binomial coefficients grow at most polynomially. Thus the transfer
has a common factor $2^{-a}/\Gamma(a)$ at each displayed order.
This argument never divides an error by the reciprocal gamma function.

\lead{The signature factors}
For a depth $d$ and $q$ prescribed pairs, the weighted version of
(12.1) is a finite sum of products of
$[z^n]F(z)^t H_Q(z,t)$ with factors of the form
\[
 r(n)p^\nu\prod_{s\ge3}r_s(\sigma)^{b_s},\qquad
 \nu+\sum_{s\ge3}s b_s\le d,\qquad
 r(n)=O(n^{-w}),\quad w=\max(q,\lceil d/2\rceil).
\]
Here $r_s(\sigma)$ counts $s$-cycles. By
\cite[Lemma~10.2]{A} the unweighted test coefficient is rational
and $O_{d,q}(n^{-\max(0,\lceil d/2\rceil-q)})$. Multiplication by
$1/\mathcal D_q$ gives the stated power. Ordered placements
also have the constant divisor $2^qq!$.
After substituting $r_s(\sigma)=nx_{s-2}/2$ and writing $b=\sum b_s$,
we find that the first possible order is $j=w-b$. Indeed
\[
 b\le\nu+\sum_{s\ge3}(s-2)b_s\le d-2b\le2j,
 \qquad q\le w=j+b\le3j,\qquad d\le2w\le6j.
\]
Since $0\le x_s\le2/(s+2)$ and $(1+p)^2/n=o(1)$, the finite
sum with $j>J$ costs $O_{T,J}(((1+p)^2/n)^{J+1})$. For $j\le J$
expand $n^w r(n)$ and the transferred factor through order $J-j$.
Their combined errors, including the signature monomials, satisfy
the same bound. The cutoffs include every $d,q$ that can contribute
through order $J$, so the coefficients are independent of the disc
and of any increase in the cutoffs.

\lead{Normalization}
At $j=0$ we have $d=q=0$, with just the trivial and sign
characters. We have proved
\[
 n^{1-a}Z_\sigma(t)=\frac{2\cdot2^{-a}}{\Gamma(a)}
 \left(1+\sum_{j=1}^J\frac{\widehat C_j(t,p,\mathbf x)}{n^j}\right)
 +O_{T,J}\left(\frac{(1+p)^{2J+2}}{n^{J+1}}\right)
\]
with $\widehat C_j$ polynomial of weight at most $2j$. At $t=1$
the leading value is $\sqrt{2/\pi}$, so the denominator below
stays bounded away from zero. Since $n=2D$,
\[
 D^{(1-t)/2}P_{\rm all}(t)
 =2^{a-1/2}\frac{n^{1-a}Z_\sigma(t)}{n^{1/2}Z_\sigma(1)} .
\]
Series division preserves the weight bound. Indeed products with
total index $k$ have weight at most $2k$ and contribute
$O_{T,J}(((1+p)^2/n)^k)$ for the finitely many products needed.
This gives
$C_1=(\widehat C_1(t,p,\mathbf x)-\widehat C_1(1,p,\mathbf x))/2$.
The component error from Section~\ref{sec:measure} is at most
$2D^{(1+T)/2}T^D\epsilon$, smaller than every fixed inverse power
of $D$. This proves \eqref{add}.

For $J=0$ and $1<r<2$, $G$ is bounded away from zero on $|t|=r$.
The function $E_\C(t)=M_D(t)/G(t)-1$ extends holomorphically across
zero since $K\ge1$. The maximum modulus principle gives \eqref{law}.
On arbitrary compact sets avoiding $-2,-4,\ldots$, the same argument
at zero and division elsewhere give the relative version of
\eqref{add}.

For bounded $p$ the error in \eqref{law} is thus $O(D^{-1})$ on
each compact subset of $|t|<2$, as required in both conjectures.

\lead{The holomorphic case}
For $p=0$, evaluating the quotient by $t$ at zero gives
\[
 \mathbb P_\C(K=1)=\frac{\sqrt\pi}{2\sqrt D}\bigl(1+O(D^{-1})\bigr).
\]
For the first two cumulants set $t=e^s$ near $s=0$. The logarithm of
$1+E_\C(e^s)$ is $O(D^{-1})$ on a fixed small disc and its first two
derivatives at zero have the same bound by Cauchy's formula. Using the
digamma and trigamma values
$\psi(1/2)=-\gamma-2\log 2$ and $\psi'(1/2)=\pi^2/2$ yields
\[
 \E_\C K=\tfrac12(\log D+\gamma+2\log 2)+O(D^{-1}),\qquad
 \operatorname{Var}_\C K=\E_\C K-\frac{\pi^2}{8}+O(D^{-1}).
\]
Here $\gamma$ is Euler's constant.

\lead{Uniqueness}
Uniqueness concerns expansions valid for \emph{all} admissible cutoffs.
A single bounded cutoff need not determine a polynomial in $p$.
To compare two universal families, fix any nonnegative integer $p$,
choose a cutoff that includes it and take
$N_s=M y_s+O(1)$ for $1\le s\le 2j$, with $y_s>0$ and
$\sum(s+2)y_s<2$. Use the remaining budget
$2M-p-\sum_{s\le2j}(s+2)N_s$ for zeros of order $2j+1$, at
cost $2j+3$ each, rounding down. Hold $N_{2j+1}$ fixed and increase
$N_1$ by at most three to ensure $\sum s N_s-p\equiv0\bmod 4$.
Set $g=1+(\sum_s sN_s-p)/4$. The total number of germs is
$p+\sum_s(s+2)N_s=2M+O_j(1)$, so $D=M+O_j(1)$ and
$x_s\to y_s$ for $1\le s\le2j$. Since $y_1>0$ we have
$g\to\infty$. The positive volume estimate in \cite[Lemma~8.1]{A}
gives a non-hyperelliptic component for large $M$.
At the first order $j$ where the polynomials differ, multiply
the difference by $D^j$ and pass to this limit away from the zeros
of $G$. The difference vanishes on an open set of $y$ and $t$,
for every fixed $p$, hence identically.

\section{Small components of the saddle connection graph}\label{sec:orbits}
We prove the concentration estimate \eqref{leaf} and identify the
orbits needed for \eqref{small}. Use the scales and typicality
conditions of Section~\ref{sec:complex}. Let $t_0$ and $t_1$ count
edges whose two ends lie on cycles of length at most $H$ and
$H^3$, respectively. Let $J_0$ consist of short rows incident to
an edge between short rows. An edge counted by $t_0$ need not
meet a short row.

\subsection{The cost of a small orbit}\label{sec:expo}
The components of the horizontal graph correspond to the orbits
of $\langle\sigma,\alpha\rangle$ on germs. A step rotates at a
singularity or follows a saddle connection. The row graph of
\cite[\S2.1]{A} has cylinders as vertices and may be connected even on $B_h$.
On $B_h$ choose an orbit $U$ with $0<s=|U|\le n/2$. It is a union
of $\beta$-cycles and $N(U,U)=s$. On a typical diagram, (5.1) gives
\[
 s/2\le s-s^2/n\le C(s\sqrt{\Lambda/n}+\Lambda),
 \qquad s\le 4C\Lambda
\]
for large $n$. All $b=s/2$ matching edges in $U$ are counted by
$t_0$, since $\Lambda=o(H)$.

On the full stratum with reciprocal stabilizer weights, the cutoff
argument of Section~\ref{sec:measure} gives
\[
 \mathbb P(B_h)=
 \frac{\E_\alpha\sum_\varpi I\,\one_{B_h}}
      {\E_\alpha\sum_\varpi I},
 \qquad \E_\alpha\sum_\varpi I\sim4F_n\asymp n^{-1/2}
\]
by \cite[Proposition~3.1]{A} and (8.1). The following estimates
concern the numerator, before division by this denominator.

\lead{Exposing short cycles}
By \cite[Lemma~5.4]{A} we can discard atypical diagrams at cost
$O_A(n^{-A})$ for every fixed $A>0$. For $t_1\ge L^{110}$
use (7.1) at cutoff $H^3$ and the crude bound $n^{O(K_0)}$
on the sum over typical pairings. This costs at most
$n^{O(K_0)}\sum_{a\ge L^{110}} n^{-a/40}$,
again smaller than any fixed inverse power. Both estimates
also hold for the independent weight $\mathcal U$.

Fix $t_0=s_0\ge1$ and expose the boundary words meeting these
$s_0$ edges. An internal pair of positions $u,v$ gives the two
arrows from $u$ to the successor of $v$ and from $v$ to the
successor of $u$. On the letters, each arrow acts by $\sigma$.
Let $q$ count the directed cycles of length at least three.
There are no directed two-cycles. A loop requires a pole.

We retain the dependence on $q$ in the proof of
\cite[Proposition~7.3]{A}. With $a$ exposed letters there are
$a-2s_0$ directed paths, including isolated positions.
For fixed word lengths and internal pair positions, the number
of injections of letters is at most
$n^{a-2s_0+q}(1+p)^{2s_0}$. Each consistent injection determines
$a-s_0$ pairs with probability at most $2n^{-a+s_0}$, since
$a\le 2K_0H=o(\sqrt n)$. The lists of word lengths and positions
cost at most $H^{4s_0}L^{O(s_0)}$ by \cite[Lemma~7.1]{A}.

We use (6.5) to bound both $I$ and $\mathcal U$. Sum its additive
error once over the original diagrams. For each specification
restrict the remaining majorant to typical completions with
$t_0=s_0$ and $t_1<L^{110}$. Apply (7.6) at $u=1$ to this sum,
taking it to be zero on all other completions. Indeed, outside the exposed words a cycle losing
letters must have length greater than $H$, by $t_0=s_0$.
Those of length at most $H^3$ lose fewer than $L^{110}$ letters in
total, and the longer ones lose at most $2K_0H$ in total. Thus
every unexposed cycle survives, and (7.5) bounds the product on
rows with no exposed word by a constant times the product on the
corresponding residual rows.

The majorant (7.6) depends only on the residual cycle type. We
average it over a uniform remaining matching, conditioning only on
the specified pairs. By \cite[Lemma~7.2]{A} the residual size is
$N=n-2a+2s_0$, and at most $p+2(a-2s_0)<N^{1/30}$ letters of the
residual first factor lie in cycles of length one or two.
For at most $2K_0<N^{1/200}$ residual cycles we may thus use
the type bound $3/z_\lambda$ of \cite[Lemma~4.1]{A} and then
drop the cycle cutoff. The at most $2s_0$ rows meeting exposed
words cost $(CH)^{2s_0}$, since balance bounds the other word
length by $2H$. Selecting their surviving partners costs at most
one harmonic sum per partner, and the unselected cycles have
coefficient $F_{N-\sum l_i}\ll n^{-1/2}$, since
$\sum l_i\le4s_0H=o(n)$. The resulting conditional bound per
specification is $O(n^{-1/2}H^{2s_0} L^{O(s_0)})$.
Thus the joint cost for fixed $s_0,q$, after summing over injections,
is bounded by
\[
 n^{-1/2} n^{-s_0+q} H^{6s_0}L^{O(s_0)} .
\]

\lead{Separating the small orbit}

The arrows on $U$ form $\sigma|_U$. The other $2(s_0-b)$
endpoints are sources of the remaining arrows. Their targets
also lie outside $U$, since both $\alpha$ and $\beta$ preserve $U$.
Thus the two sets contain at most $\lfloor2b/3\rfloor$ and
$\lfloor 2(s_0-b)/3\rfloor$ long arrow cycles, respectively. Hence
\[
 s_0-q\ge\lceil b/3\rceil+\lceil(s_0-b)/3\rceil.
\]
If $s_0>b$, the right hand side is at least two.
For $s_0\le3$ the terms with $s_0-q\ge2$ in the exposure bound
sum to at most $n^{-1/2-31/20+o(1)}$.
For $s_0\ge4$, group $s_0=3m-2,3m-1,3m$ and use
$s_0-q\ge\lceil s_0/3\rceil$. Since $H=n^{1/40}$, their sum
is at most
\[
 C n^{-1/2}\sum_{m\ge2}
    \left(\frac{H^{18}L^C}{n}\right)^m
 = n^{-1/2-11/10+o(1)} .
\]
The factor counting possible $q$ is absorbed in $L^{O(s_0)}$.
In particular, among diagrams with a small orbit the total
weight outside $t_0=b\le3$, $b-q=1$ is
$O(n^{-1/2-11/10+o(1)})$, for either $I$ or $\mathcal U$.

\subsection{The four remaining types}
It remains to treat $s_0=b\le3$ and $b-q=1$. If $a$ letters of $U$
are fixed by $\sigma$, then $a+3q\le 2b$, so $a\le3-b\le2$.
Here the possible cycle types of $\sigma|_U$ are $(1,1),(4),(3,1),(3,3)$
since the nontrivial cycles have length at least three and their
number is $b-1$.
There are $O((1+p)^a n^q)$ choices for the cycles of $\sigma$
on $U$ and their internal matching, since $2b\le6$. Each matching
has probability $O(n^{-b})$.

Fix one such choice. Each row meeting $U$ has one side of length
at most six. By balance its total length $m_i$ satisfies
$m_i-24\le\Delta_i^2/m_i\le\Lambda$, so the row is short.
Every occurrence from $U$ is matched within $U$.
Consequently the rows meeting $U$ are exactly $J_0$, since $s_0=b$.
Before averaging over the other letters we retain typicality and
$s_0=b$. The unmarked integral satisfies
\[
 I\le C\prod_{i\notin J_0} U_i
       \prod_{i\in J_0}\big(Cm_i e^{-c\Delta_i^2/m_i}\big)
       +\mathcal E_n .
\]
This is (6.6) for the unmarked integral. Here $\mathcal E_n$
denotes an error at most $\exp(-cR+C K_0 L)$, as in
\cite[Section~6]{A}. There is no sum over
possible marked rows. The additive error is summable as in Section~7
of \cite{A}.

The remaining matching is uniform on $N=n-2b$ letters when
conditioned only on the fixed internal pairs. The permutation
multiplying it is the restriction of $\sigma$. In the bound
just obtained retain only the cutoff of $2K_0$ cycles and
the necessary length bound $l_i\le H$ on the outside partners.
The restriction of $\sigma$ has at most $p\le N^{1/30}$ letters
in cycles of lengths one or two, and $2K_0\le N^{1/200}$ for large
$n$. Apply \cite[Lemma~4.1]{A} with weight $3/z_\rho$, then drop this
cutoff. A cycle of length $l$ paired to a cycle of length $j\le6$
in $U$ has $(l-j)^2/(l+j)\ge l-18$, so its cost is at most
$C(1+l)e^{-cl}$. There are $k\le6$ such partners, and
boundedly many pairings on these and the fixed cycles. Selecting
the partners in order costs $1/l$ each in the cycle index.
By (3.4) and (3.6) the conditional sum of the main bound is
at most a constant times
\[
 \sum_{k=0}^6\ \sum_{1\le l_1,\ldots,l_k\le H}
 F_{N-\sum l_i}\prod_{i=1}^k\frac{(1+l_i)e^{-cl_i}}{l_i}
 \ll n^{-1/2}.
\]
Indeed $6H=o(n)$ and each series converges. Since $q-b=-1$
and $a\le2$, summing over the four types and adding the discarded
weight gives a numerator $O((1+p)^2 n^{-3/2})$. Division by
$\E_\alpha\sum_\varpi I$ gives $\PP(B_h)\ll(1+p)^2/n$.

\subsection{The two directions}
Restricting to the non-hyperelliptic part costs at most a factor
$(1-\epsilon)^{-1}$ in the upper bound. The labelling and
stabilizer argument of Section~\ref{sec:measure} applies to either
direction. Under ordinary counting on the full stratum the
hyperelliptic fraction is at most $n\epsilon$, since $|\Aut S|\le n$.
Rotation through a quarter-turn preserves the grid and every component.
The union bound now gives \eqref{leaf}, even with a limit superior
in the tile cutoff. This proves simultaneous concentration without
an independence assumption.

To identify the joint limit, fix a connected fully labelled component.
Choose one connected component of the finite cover obtained by
labelling the preimages of the singularities on the orientation
double cover, including the regular preimages of the poles. This is
an invariant arithmetic orbifold by \cite[\S4.3]{DGZZmeanders}.
Doubling lengths makes the relative periods upstairs integral.
Conversely, by \cite[Proposition~4.3(1)--(2)]{DGZZmeanders}, the
involution pairs the unit tiles with no fixed tile. The quotient,
rescaled to tile side $1/2$, recovers the downstairs grid. Thus
cutoffs of $N$ tiles downstairs and $2N$ upstairs correspond exactly.
An odd bound upstairs gives the same count as the preceding even bound.
The finite degree of this lift cancels in ratios with reciprocal
stabilizer weights by orbit--stabilizer. The generic stabilizer
argument of Section~\ref{sec:measure} applies at both levels.
Upstairs one can bound the automorphism order by the number of
outgoing horizontal rays at the marked lifts.

The marginal densities exist by Section~\ref{sec:measure} and
rotation. Both pullbacks have the same respective densities on
the chosen lift, since each event selects whole fibres there.
By \cite[Proposition~4.21]{DGZZmeanders} the downstairs
horizontal diagram is constant on the Re-leaf through each integral
point upstairs. Rotation gives the analogous statement for the
vertical diagram on the Im-leaf. The inverse images of $B_h$ and
$B_v$ are therefore Re-invariant and Im-invariant, respectively,
in the sense of \cite[Definition~4.14]{DGZZmeanders}. Applying
\cite[Theorems~4.8 and~4.16]{DGZZmeanders} on the chosen lift and
descending to the component gives
\[
 \PP(B_h\cap B_v)=q_h^2,\qquad
 \PP(B_h\cup B_v)=2q_h-q_h^2 .
\]
These identities hold on the unlabelled component too, since
relabelling preserves both events. This proves the existence
assertion of Theorem~\ref{th:limit} and the joint formula in
Theorem~\ref{th:orbits}. On the full stratum one must average
the componentwise probabilities.

\section{A polynomial for partial pairings}\label{sec:local}

Let $\gamma$ be a permutation of $d$ positions, $d$ positive and
even. Match the positions by a fixed-point-free involution $\tau$
and put $\pi=\gamma\tau$. A partial pairing $\rho$ selects disjoint
pairs of cycles of $\pi$. Write $c$ for the number of cycles and
$j$ for the number of selected pairs. Each selected pair is an
internal row. The remaining $c-2j$ cycles will face the outside.

For the internal rows keep one variable for each edge of $\tau$
meeting them. An edge meeting these rows only once gives a free
end. An edge meeting them twice is shared, even if both occurrences
are in the same row. Form the graph on internal rows with the
shared edges. If some component has no free end, give the
configuration weight zero. Otherwise use the integral of
Section~\ref{sec:measure}, with one rate-one exponential density
per variable, the equal-perimeter equations and the factors $g_0$,
without a lattice factor. In any linear relation between the rows,
a free end forces the coefficient of its row to vanish. This
propagates along a spanning tree in each component, proving full
rank. An empty positive cone gives zero and the empty collection
of rows has weight one. Denote this weight by
$W_{\rm int}(\gamma,\tau,\rho)$ and put
\begin{equation}\label{local}
 T_\gamma(v,t)=\sum_{\tau,\rho}
 t^j v^{c-2j} W_{\rm int}(\gamma,\tau,\rho).
\end{equation}
Conjugation relabels the distinguishable cycles. Thus $T$ depends only
on the cycle type of $\gamma$. In the tables, $31$ denotes $(3,1)$, and similarly for the other types.

\begin{lemma}\label{tab}
In the following table the multiplicities count matchings.
\[
\begin{array}{cclc}
\toprule
 \gamma&\text{types of }\pi&T_\gamma(v,t)&T_\gamma(1,1)\\
\midrule
 11&(2)&v&1\\
 2&(1,1)&v^2&1\\
 31&3(3,1)&3v^2&3\\
 4&(4),\,2(2,1,1)&v+2v^3+2(Z-1)tv&1+2Z\\
 33&3(6),\,9(4,1,1),\,3(2,2,2)&3v+12v^3+9Ztv&15+9Z\\
\bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
A pair on two positions is forced. On four positions a three-cycle
and a fixed point give three choices for the mate of the fixed
point. On a four-cycle there is one pairing by diagonals and two
by adjacent pairs. For two triples there are nine choices with
one edge between them, giving type $(4,1,1)$. Of the six bijections
between triples, three preserve cyclic order, giving a six-cycle,
and three reverse it, giving three two-cycles.

A complete pairing has no free end. In types $(2,1,1)$ and
$(4,1,1)$ each singleton's mate is in the longer word. Pairing
a singleton to that word would force the sum of its other lengths
to vanish. Pairing the singletons gives $U(1,1)=Z-1$.
In type $(2,2,2)$ the three edges join distinct pairs of words,
so the perimeters are $a+b,b+c,a+c$. Pairing the first two sets
$a=c$, with unit Jacobian. Their integral is
\[
 \int_0^\infty g_0(s)\int_0^s e^{-2a-(s-a)}\dd a\dd s
 =\int_0^\infty (e^{-s}-e^{-2s})g_0(s)\dd s=1 .
\]
Here $(e^{-s}-e^{-2s})g_0(s)=s e^{-s}$. Three choices of row for
each of three matchings give the coefficient $9(Z-1)+9=9Z$
of $tv$ in $T_{33}$. Both integrals are shown in Figure~\ref{fig:pair}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[y=.88cm,word/.style={draw=ink,rounded corners=2pt,
  minimum width=1.12cm,minimum height=6.5mm,inner sep=3pt,fill=white},
  paired/.style={word,fill=link!9,draw=link,thick},font=\small]
 \node[paired](p) at (-1.6,0) {$b$};
 \node[paired](q) at (1.6,0) {$c$};
 \node[word](r) at (0,1.28) {$2a+b+c$};
 \draw[ink] (p) -- node[above left] {$b$} (r) -- node[above right] {$c$} (q);
 \draw[ink] (r.140) .. controls +(-.45,.84) and +(.45,.84) ..
 node[above] {$a$} (r.40);
 \node at (0,-.78) {$(4,1,1)\qquad Z-1$};
 \begin{scope}[xshift=6.1cm]
 \node[paired](s) at (-1.6,0) {$a+b$};
 \node[paired](h) at (1.6,0) {$b+c$};
 \node[word](j) at (0,1.28) {$a+c$};
 \draw[ink] (s) -- node[above left] {$a$} (j) -- node[above right] {$c$} (h)
 -- node[above] {$b$} (s);
 \node at (0,-.78) {$(2,2,2)\qquad 1$};
 \end{scope}
\end{tikzpicture}
\caption{The lower cycles of $\gamma\tau$ form the selected row.
The two lower words use disjoint lengths on the left and share $b$ on the
right. Each diagram gives the cycle type and the integral.}
\label{fig:pair}
\end{figure}

We use $T_\gamma(t-1,t)$ in Section~\ref{sec:first} and
$T_\gamma(1,1)$ in Section~\ref{sec:restore}.

\section{The first correction to the cylinder law}\label{sec:first}
\subsection{Keeping the row variable in the trace}
At $t=1$, the leading traces of positive even depth vanish
\cite[Proposition~12.1]{A}. To calculate their values at other
$t$ we go back to the trace before the cancellation. An omitted
cycle still has weight $-1$. Its alternative now has weight $t$.

Use the conditional character and the uniform law of
Section~\ref{sec:complex}. Fix an integer $d\ge1$ and take $n\ge2d+2$.
For a permutation $\gamma$ on $d$ positions put $r=\lceil d/2\rceil$ and
\begin{align*}
 \Tr_{\A,\gamma}(\beta)
 &=\sum_{\theta\vdash d}\chi^\theta(\gamma)
    \E_{\alpha'}\chi^{(n-d,\theta)}(\beta\alpha_\A\alpha'),\\
 S_\gamma(n;t)&=\frac1{F_n(t)}
 \sum_{q=0}^r\frac1{\mathcal D_q}\E_0\sum_{\varpi}t^K
  \sum_{|\A|=q}\Tr_{\A,\gamma}(\beta)\nabla_\A W .
\end{align*}
This is (12.5), with the row variable retained.
We identify coefficients for real $1/2<t<1$, where $F_n(t)>0$ for $n\ge2$, and use polynomiality only at the end.

\begin{lemma}\label{trace}
For each fixed such $t$,
\[
 S_\gamma(n;t)=n^{-r}M_\gamma(t)+O_{d,t}(n^{-r-1}).
\]
For even $d$ one has $M_\gamma(t)=T_\gamma(t-1,t)$. For types
$(1)$ and $(3)$ the values are $-u$ and $-3u^2$, respectively.
\end{lemma}
\begin{proof}
The projection estimates in the proofs of
\cite[Propositions~12.1 and~12.3]{A} concern operators on
injective tuples, before any summation over diagrams. We describe
the passage to the weighted sum. Write $O_{\rm test}(b_n)$ for
a fixed finite combination of the test products of
Section~\ref{sec:complex}, with coefficients of size $O(b_n)$
independent of the placements. This is a coefficient bound.
For example $r_1(\beta)/n$ is $O_{\rm test}(n^{-1})$ although
it equals one at the identity. For each test, after summing
over placements and integrating the \emph{whole} difference,
Section~\ref{sec:complex} gives
\[
 \frac{[z^n]F(z)^tH(z,t)}{F_n(t)}=H(1,t)+O_t(n^{-1}).
\]
Thus an $O_{\rm test}(n^{-r-1/2})$ error, including the prescribed
matching probability, contributes $O_{d,t}(n^{-r-1/2})$ to
$S_\gamma$. This suffices to identify the limit of $n^r S_\gamma$.
For the error term return to the exact coefficients. By \cite[Lemma~10.2]{A}, the raw coefficient $c(n)$ of a test is rational and
$O_d(n^{q-r})$ for $0\le q\le r$. Including the matching probability gives
\[
 c(n)/\mathcal D_q=n^{-r}\big(c_*+O_d(n^{-1})\big)
\]
with $c_*$ possibly zero. For instance at $d=q=1$ the leading
raw test is
$\one_{\beta a=b}+\one_{\beta b=a}$ for $\A=\{\{a,b\}\}$,
with multiplier $1/(n-1)$ after weighting. Thus the exact
expansion has integer orders with remainder $O_{d,t}(n^{-r-1})$
after its leading term. We need only determine the latter.

\lead{Even size}
For clarity we specify the part of the tuple calculation that
we use. Let $\rho_d$ act on the letters of injective $d$-tuples,
let $R_\gamma x=x\circ\gamma^{-1}$ permute the positions,
and let $P_d$ project orthogonally onto the intersection of
the kernels of all coordinate deletions. By (12.6),
\[
 \Tr_{\A,\gamma}(\beta)=\Tr\big(
\rho_d(\beta\alpha_\A)R_\gamma P_d\,\E_{\alpha'}\rho_d(\alpha')\big).
\]
For $e=d-2q$ and $N=n-2q$, the leading operator places the $2q$
names in distinct positions. On the other $e$ positions it sums
over matchings, with the centred kernel
$\prod_j(\mathbf 1_{x_j=y_j}-1/N)$ on distinct unnamed tuples.
The scalar for each matching is $n^{-e/2}$. In the proof of
\cite[Proposition~12.1]{A} the projection error is
$O_d(n^{-1/2})$ relative to this scale, and replacing the free
projection by the centred kernel costs $O_d(N^{-1})$ in operator
norm. The error operators, also after multiplication by $R_\gamma$,
commute with permutations of the unnamed letters and are
equivariant under relabelling. Thus the trace bound following
\cite[Lemma~10.2]{A} converts each operator error into a test
error of the same size. Since
$n^{-e/2}/\mathcal D_q=n^{-r}(1+O_d(n^{-1}))$, these errors
are admissible by the preceding paragraph.

The prescribed pairs and the free matching together give a
matching $\tau$ of the $d$ positions. Conversely a matching,
a subset of $q$ of its edges and an injection of letters at
their ends recover the original data. Thus there is no further
divisor. Let $x$ denote the initial tuple and $y$ its value
after the kernel acts. Putting $\pi=\gamma\tau$, the trace requires
$x_{\pi(j)}=\beta y_j$ with $y_j=x_j$ on named positions.
These equations determine $y$ from $x$. Once the named equations
hold, the free entries of $y$ are distinct and avoid all names.
Choosing $-1/N$ at a free position $j$ removes the equation
$x_{\pi(j)}=\beta x_j$. Call this a cut. A cycle with $k>0$
cuts gives $k$ paths, including isolated positions. On a cycle
with a name at most $k-1$ initial letters are free, so the
cut factors give a loss of at least $n^{-1}$.

If all cut cycles are unnamed and there are $k>0$ cuts in total,
the paths give $n^k$ times the joint injective count on the uncut
cycles, up to $O_{\rm test}(n^{k-1})$. Indeed a collision with
another path or a retained letter removes a free choice.
A collision within a path replaces that choice by a short cycle
test, and further identifications cannot increase the number of
free paths \cite[Lemma~10.2 and proof of Proposition~12.1]{A}.
Since $n/N=1+O_d(n^{-1})$, the leading contribution of all
nonempty cut sets on an unnamed cycle of length $s$ is
$\sum_{k=1}^s(-1)^k\binom sk=-1$.
We next sum over placements of the names. Each uncut cycle
has a specified origin. For $h$ such cycles of length $s$,
ordered by their position sets, there are
$s^h(r_s(\beta))_{\underline h}$ choices of distinct cycles and
origins. These choices determine all names on the selected cycles
and cancel the corresponding cycle-index divisors. The two orders
of the sides of an internal row cancel its divisor two, even
when their lengths agree.

Fix the pairs of retained cycles that form internal rows.
An unnamed cycle outside these rows is either omitted with
coefficient $-1$ or retained with an unrestricted opposite side.
In the latter case its multiplier is $t$ by \eqref{partner}, since
the length density of the word has mass one. If this exterior
cycle carries a name, toggle its edge in the finite difference.
At $z=1$ the factor $t\Psi_1(s)$ is independent of its perimeter.
The unrestricted side supplies a free end. The component at the
other endpoint has that endpoint free before sharing and meets
the exterior row after sharing. Thus the closed-component test
is unchanged. After integrating the unrestricted side, the
remaining constraint matrices are $(0,C)$ and $C$, with identical
Gram determinants. The unused density integrates to one, and the
two terms cancel. These evaluations for bounded retained words
are justified for $|z-1|\le1/8$ by $|\Psi_z(s)|\ll e^{s/8}$.
Each variable occurs at most twice, leaving an integrable bound
by a polynomial times $\exp(-3\sum_e\ell_e/4)$ on the slice.

Let $E_{\rm int}$ consist of the edges of $\tau$ with both
ends on the selected internal rows. Only prescribed subsets of
$E_{\rm int}$ survive. For $B\subseteq E_{\rm int}$ let
$W(B)$ be the integral on the selected rows with just $B$ shared,
after removing the exterior factors. Each edge with a single
internal endpoint supplies one independent length there. Thus
\[
 \sum_{J\subseteq E_{\rm int}}\nabla_J W
 =\sum_{B\subseteq E_{\rm int}} W(B)
    \sum_{B\subseteq J\subseteq E_{\rm int}}(-1)^{|J|-|B|}
 =W(E_{\rm int})=W_{\rm int}(\gamma,\tau,\rho),
\]
where $\rho$ denotes the chosen partial pairing of cycles.
In particular, the full range $0\le q\le r$ is needed to give
zero for a complete pairing. Each internal row contributes $t$,
and each remaining cycle contributes $t-1$. Thus
$M_\gamma(t)=T_\gamma(t-1,t)$ by \eqref{local}.

\lead{Odd size}
We need only $d=1,3$. Write $d=2r-1$. Two projections in the
restriction to the unnamed letters contribute at the same order.
The negative term has depth $d-2q$ for $0\le q<r$, and the
positive term has depth $d-2q+1$ for $1\le q\le r$. By the
projection estimates in the proof of \cite[Proposition~12.3]{A},
their weights per matching, including $1/\mathcal D_q$, are
$-n^{-r}$ and $+n^{-r}$ to leading order. The same test bound
as above controls the errors.

Let $\tau$ fix one position $i$ and pair the others. Put
$\pi=\gamma\tau$ and choose a subset $J$ of the transpositions
of $\tau$.
The negative term places the names at the ends of $J$, with
$i$ unmatched. The positive term prescribes one more pair
$\{x_i,a_\circ\}$, omitting $a_\circ$ from the tuple.
The omission orders the two endpoints, so again there is no
extra divisor. These terms occur at $q=|J|$ and $q=|J|+1$.
The latter includes $q=r$, with $d+1$ names for $d$ positions.

In the positive term the equation at $i$ becomes
$x_{\pi(i)}=\beta a_\circ$. The cycle of $i$ therefore gives
a chain from $a_\circ$ to $x_i$. Among the names only $x_i$ is
missing from the inputs to $\beta$ at named positions, so free
targets must avoid $\beta x_i$. At an uncut free position this
follows from distinctness. At a cut on an unnamed cycle the
forbidden equality fixes a path origin, losing a power of $n$.
A cut on an ordinary named cycle already costs this power.
On the chain, $k>0$ cuts give $k+1$ paths, two with prescribed
endpoints, hence at most $k-1$ free origins. These losses hold
in test coefficients by the path count in \cite[\S12.3]{A}.

The uncut chain has an arbitrary gap from $x_i$ back to
$a_\circ$. No retained cycle can meet it, since the other retained
cycles are complete and disjoint. The uncut equations still
give test products by inclusion and exclusion, as every open
path has a prescribed endpoint. We can thus apply the transfer
estimate to the whole difference before computing its value at
$z=1$ along the real axis.

In the negative trace with no internal row, every nonempty
$J$ gives zero by the exterior toggle. For $J=\varnothing$
each cycle contributes $t-1=u$, with a single overall minus
sign from the projection. This gives $-u$ at size one. For
$\gamma$ a three-cycle there are three choices of $i$. In
each case $\pi$ has a two-cycle through $i$ and a singleton,
with one endpoint of the ordinary pair on each cycle. This
gives $-3u^2$.
In the positive trace, when the chain faces an unrestricted word,
sum its gap before setting $z=1$. With $a$ the remaining length
on the chain, $E,E'$ independent rate-one exponentials and $G_l$
an independent sum of $l$ such variables,
\[
 \sum_{l\ge0}z^l\E\!\left[
 \Psi_z(a+G_l+2E)-\Psi_z(a+G_l+E+E')\right]=O(1-z)
 \quad(z\uparrow1).
\]
Indeed put $v=1-z$. The identity
$\Psi_z(s)-e^{-vs}=(e^{-vs}-1)/(e^s-1)=O(ve^{-s/2})$
and $\E e^{-G_l/2}=(2/3)^l$ give a summable error.
Summing the other terms with ratio $z/(1+v)$ gives
\[
 e^{-va}\frac{1+v}{2v}
 \left(\frac1{1+2v}-\frac1{(1+v)^2}\right)+O(v).
\]
The difference in parentheses vanishes to second order.
The estimate is uniform in $a$. A singleton on a different row
contributes a bounded factor since $0\le\Psi_z\le1$ for $0<z<1$.
Thus the limit remains zero even if the singleton shares an
ordinary length with the chain.

At size three the two cycles can also form one internal row.
For the positive term keep the gap fixed and $0<z<1$ while
summing over ordinary pairs. All terms in this sum have the
same power of $z$ and the same row factor $t$. With $E_0$
the ordinary edge set and $a_0$ the extra pair, the identities
for the negative and positive traces, respectively, are
\[
 \sum_{J\subseteq E_0}\nabla_J W=W(E_0),\qquad
 \sum_{J\subseteq E_0}\nabla_{J\cup\{a_0\}} W
       =W(E_0\cup\{a_0\})-W(E_0).
\]
The ordinary edge is now shared. Any term not already zero by
the closed-component rule requires $a+s=a$, where $a$ is
its length and $s$ is the unmatched length or the extra pair
with its gap. Even with an empty gap, $s>0$. The internal terms
therefore vanish. The only surviving values are $-u$ and $-3u^2$.
\end{proof}

\subsection{Collecting the character coefficients}
We finish the proof of Theorem~\ref{th:expansion}.
Initial order one in (12.4) requires $w=1+b$ and
$3b\le d\le2+2b$. The possibilities are $d=0,1,2$ for $b=0$,
$d=3,4$ for $b=1$ and $d=6$ for $b=2$. For every positive
depth here $\lceil d/2\rceil=w$, so all subsets in
Lemma~\ref{trace} occur. For $d=0$ there is also the transfer
correction at $q=0$.

Write $a=t/2$. With $v=1-z$ we have
\[
 \sqrt{2v}\,F(1-v)=
 \frac{\sqrt{\Gamma(1+2v)}}{\Gamma(1+v)}=1+O(v^2),
\]
since the linear terms of the two logarithms cancel.
Thus the first transfer coefficient at $q=0$ comes entirely
from the gamma quotient and is $a(a-1)/2$. For $q=1$ the two
ordered names can lie on one side, on opposite sides of one
row or in different rows. The respective multipliers in
\cite[Sections~11.1 and~13.1]{A} are $1/4,1/4-Z,1/4$.
They are limits of differences. In particular on opposite sides
the two divergent terms must be combined before setting $z=1$.
The number of distinguished rows is fixed in each difference.
Inserting $t,t,t^2$ and removing the ordering gives
\[
 v_0=\frac{a(a-1)}2+
 \frac12\left(\frac t4+t\left(\frac14-Z\right)+\frac{t^2}4\right)
 =\frac{t^2}4-\frac{Zt}2 .
\]

We compute the coefficients of the other traces by column
orthogonality. For cycle type $\gamma\vdash d$, put $c_s=r_s(\gamma)$,
$z_\gamma=\prod_s s^{c_s}c_s!$ and write $(m)_{\underline a}$
for a falling factorial. The character polynomial formula of
Garsia and Goupil \cite[Proposition~I.1, (I.5)]{GG}, in the form (10.7),
gives
\[
 X_\gamma(\sigma)
 :=\sum_{\theta\vdash d}\chi^\theta(\gamma)\chi^{(n-d,\theta)}(\sigma)
 =\prod_{s=1}^d\sum_{a=0}^{c_s}
 (-1)^{c_s-a}\binom{c_s}{a}s^a(r_s(\sigma))_{\underline a}.
\]
Indeed, the sum against $\chi^\theta(\gamma)$ selects a single
column and cancels its centralizer divisor. Inverting the relation
shows that the multiplier of $S_\gamma(n;t)$, after the common
factor two from transposition, is $X_\gamma(\sigma)/z_\gamma$.
Here are all types contributing to the first correction. The last
column uses $N_s=nx_s/2$ and $r=\lceil d/2\rceil$, with $p$ and
the densities held fixed as formal variables.
\[
\begin{array}{cclc}
\toprule
\gamma&z_\gamma& X_\gamma(\sigma)&
 [n^{r-1}]\,X_\gamma(\sigma)/z_\gamma\\
\midrule
1&1&p-1&p-1\\
11&2&p^2-3p+1&(p^2-3p+1)/2\\
2&2&-1&-1/2\\
3&3&3N_1-1&x/2\\
31&3&(p-1)(3N_1-1)&(p-1)x/2\\
4&4&4N_2-1&y/2\\
33&18&9N_1(N_1-1)-6N_1+1&x^2/8\\
\bottomrule
\end{array}
\]
In fact $r_2(\sigma)=0$, and a factor of $n$ requires at least
three positions. To obtain one factor at depths three and four
requires a part $3$ or $4$. To obtain two at depth six requires
two parts $3$. Thus the remaining contributions to $\widehat C_1$
on the $n$ scale are
\begin{align*}
 v_1&=(p-1)M_1,&
 v_2&=\tfrac12\big((p^2-3p+1)M_{11}-M_2\big),\\
 v_{34}&=\tfrac x2\big(M_3+(p-1)M_{31}\big)+\tfrac y2M_4,&
 v_6&=\tfrac{x^2}8 M_{33}.
\end{align*}
Substitution from Lemmas~\ref{tab} and~\ref{trace} gives
$\widehat C_1(1)=1/4-Z/2$. Subtracting this constant from
$v_0+v_1+v_2+v_{34}+v_6$ and dividing by two gives \eqref{first}
on $1/2<t<1$, hence identically by polynomiality.

\lead{The principal stratum}
At $p=y=0$ and $x=2/3$ the polynomial simplifies to
\[
 \frac{13}{12}u+\left(\frac Z4-\frac98\right)u^2+\frac{u^3}3.
\]
Use \eqref{add} with $J=1$. Its analytic remainder and its
first derivative are $O(D^{-2})$ at both $t=1$ and $t=0$ by
Cauchy's estimate on fixed circles. Since $C_1(1)=0$ and
$G(1)=1$, differentiating at one gives
\[
 \E_\C K=\tfrac12\log D+G'(1)+\frac{13}{12D}+O(D^{-2}).
\]
At zero $P_\C(0)=G(0)=0$, so
$M_D'(0)=\sqrt D\,\PP_\C(K=1)$. Using $G'(0)=\sqrt\pi/2$
and $C_1(0)=(\pi^2-61)/24$ gives
\[
 \PP_\C(K=1)=\frac{\sqrt\pi}{2\sqrt D}
 \left(1+\frac{\pi^2-61}{24D}+O(D^{-2})\right).
\]
For the one-cylinder numerator, compare
\cite[(4.33), Remark~4.10 and Proposition~4.12]{DGZZvol}
and the two-point differences in \cite[(7)]{ZografTwo}.
More generally, for odd orders and bounded $p$, the finite sum of
Zhang and Zhao \cite[Proposition~C.1 and p.~112]{ZZ} also gives
the next order. For the first correction take $r=1$ there. The
relative remainder is $O_P(D^{-2})$ for $p\le P$, and the signed
multiplier of $L_j$ is $(-1)^j(2j-1)!!/\mathcal D_j$ for $1\le j\le3$.
Here $L_j$ is the coefficient of $w^{2j}$ in
$(1-w)(1+w)^{p-1}\prod_{s>0}(1+w^{s+2})^{N_s}$. Hence
\[
 L_1=(p-1)(p-4)/2,\quad L_2=(p-2)N_1+O_p(1),\quad
 L_3=N_1^2/2+O_p(D).
\]
Their respective multipliers to leading order are $-1/(2D)$,
$3/(4D^2)$ and $-15/(8D^3)$. The gamma quotient and division
by the volume contribute $-1/8+\pi^2/24$ to the coefficient of
$D^{-1}$. The sum is
\[
 -\frac{(p-1)(p-4)}4-\frac18+\frac{\pi^2}{24}
 +\frac34(p-2)x-\frac{15}{16}x^2=C_1(0,p,x,0).
\]

\section{Distance from the permutation law}\label{sec:distance}
Give a permutation of $m$ letters weight
$\prod_c(\zeta(2|c|)/2)$, the product being over its cycles.
By the cycle index the number of cycles has generating function
$Q_D$ below when $m=\lfloor D/2\rfloor$. We use the coefficient
norm indicated alongside it.
\[
 \Phi_m(t)=[z^m]\exp\left(\frac t2
       \sum_{j\ge1}\frac{\zeta(2j)}{j}z^j\right),\qquad
 Q_D(t)=\frac{\Phi_m(t)}{\Phi_m(1)},\qquad
 \|f\|_r=\sum_{k\ge0}|[t^k]f|r^k .
\]
For even $D$ this is the reference law in
\cite[\S1.3]{ZZ}, based on the permutation model in
\cite[Sections~1 and~3]{DGZZ22}. We use the floor to extend
the comparison to odd dimensions. For the general mod-Poisson
limit of weighted cycle counts see
\cite[Theorem~4.4]{NZ}. In that notation the logarithmic coefficient
is $1/2$ and the regular part at the dominant singularity is
$(\log 2)/2$. We need the next term as well as the limit.
Let $\delta=D-2m$,
$\lambda=\tfrac12\log D$ and $S=(1+p)^2$. The two coefficients
that determine the distance at $r=1$ are
\begin{align*}
 B&=\frac{p^2-5p+4-Z}{4}+\frac{\delta}2
       +\frac{2Z-1}4 y+\frac{3+9Z}{16}x^2,\\
 b_2&=\frac34(p-2)x+\frac{Z-1}2 y+\frac{9Z}{16}x^2 .
\end{align*}
We take total variation distance to be the supremum over events,
or half the coefficient norm of the difference at $r=1$.
Thus \eqref{norm} below gives \emph{twice} the total variation
distance. The terms with coefficients $B$ and $b_2$ come from
the first two powers of $t-1$ after removing the common
factor $G(t)$ in the first correction.
\begin{theorem}\label{th:distance}
Let $X$ be standard normal. In the pole range of \eqref{law}, uniformly
over the signatures,
\begin{equation}\label{norm}
 \|P_\C-Q_D\|_1=\frac1{D\sqrt\lambda}
       \E\left|BX+\frac{b_2}{\sqrt\lambda}(X^2-1)\right|
       \left(1+O(\lambda^{-1/2})\right).
\end{equation}
In particular,
\begin{equation}\label{rates}
 \|P_\C-Q_D\|_1\asymp
 \frac{|B|}{D\sqrt{\log D}}+\frac{S}{D\log D}.
\end{equation}
For each fixed $r>1$ we have
\begin{equation}\label{weighted}
 \|P_\C-Q_D\|_r=O_r(SD^{(r-3)/2}).
\end{equation}
If $p\to\infty$, then
\[
 \|P_\C-Q_D\|_1\sim\frac{p^2}{2D\sqrt{\pi\log D}},\qquad
 \|P_\C-Q_D\|_r\sim\frac{(r-1)G(r)}4 p^2D^{(r-3)/2}\quad(r>1).
\]
\end{theorem}
For analytic Poisson approximation in several metrics see Hwang
\cite{Hwang}. We use the Poisson--Charlier differences of
\cite[Section~3]{BKN} and the orthogonality in \cite[Section~2.1]{ZH}.
For signed approximations obtained by truncating a mod-Poisson
residue, see \cite[p.~4]{MNV} and \cite[Section~3.3]{CDMN}.
The latter uses the full norm for total variation. Here the two
residues have the same limit, and their first two differences can
be comparable after Poisson smoothing.

\subsection{Where the linear term can vanish}
\begin{lemma}\label{separate}
For integers $p\ge0$, $\delta\in\{0,1\}$, uniformly on the
real triangle $x,y\ge0$, $3x+4y\le2$, one has
$|B|+|b_2|\asymp S$. The equation $B=0$ on this real triangle
is possible only for
\[
 (p,\delta)=(1,0),(4,0),(2,1),(3,1).
\]
For each listed pair there is a solution on $y=0$. No solution
arises from a finite signature.
\end{lemma}
\begin{proof}
The triangle contains every possible pair $(x,y)$, since
$2D=p+\sum_{s\ge1}(s+2)N_s$. For large $p$, $B\sim p^2/4$
uniformly. For bounded $p$ the
density terms in $B$ range from zero to $(3+9Z)/36$ by convexity
and comparison at the vertices. Hence if $B=0$ the even integer
$p^2-5p+4+2\delta$ lies in $[-1/3,Z]$ and must be zero. This gives the list.
Then
\[
 (3+9Z)x^2+4(2Z-1)y=4Z .
\]
In particular $x\le x_0=\sqrt{4Z/(3+9Z)}<0.61$.
For $0\le x\le1/2$ substituting $y=(2-3x)/4$ gives a convex
quadratic smaller than $4Z$ at both endpoints, where it takes the
values $4Z-2$ and $(13Z+1)/4$, respectively. Thus $x>1/2$
and $y<1/8$. If $p=1$, then
\[
 b_2=x(-3/4+9Zx/16)+(Z-1)y/2<0
\]
since $1.64<Z<1.65$ gives the strict upper bound
$\tfrac12(-3/4+9\cdot1.65\cdot0.61/16)+0.65/16<0$.
In the other three cases $p\ge2$ and the $x^2$ term is strictly
positive. Conversely $(x_0,0)$ works for all four pairs. Compactness now proves the lower bound, and the upper
bound is immediate.

For rational $x,y$, irrationality of $Z$ would force
$3x^2-4y=9x^2+8y-4=0$, whence $x^2=4/15$, impossible.
\end{proof}

\subsection{Two Poisson differences}
\begin{proof}[Proof of Theorem~\ref{th:distance}]
The series $H(z)=\sum_{j\ge1}(\zeta(2j)-1)z^j/j$ is analytic
for $|z|<4$ and $H(1)=-\sum_{l\ge2}\log(1-l^{-2})=\log 2$.
Apply the transfer in Section~\ref{sec:complex} to
$(1-z)^{-t/2}\exp(tH(z)/2)$. For $|t|\le T$ the leading term of
$m^{1-t/2}\Phi_m(t)$ is $2^{t/2}/\Gamma(t/2)$. Keeping the first
correction and accounting for $2m=D-\delta$ gives uniformly
\[
 D^{-u/2}Q_D(t)
 =G(t)\left(1-\frac{u^2/8+\delta u/2}{D}\right)+O_T(D^{-2}).
\]
To see this, set $a=t/2$ and use $H'(1)=\sum_{\ell\ge2}
(\ell^2-1)^{-1}=3/4$. The gamma quotient contributes $a(a-1)/2$ at order $m^{-1}$,
and the linear Taylor term of $e^{aH(z)}$ contributes
$-a(a-1)H'(1)$ inside the same gamma prefactor. Subtracting
the value at $a=1/2$ gives $-u^2/16$ in powers of $m^{-1}$.
Now $1/m=2/D+O(D^{-2})$ and
$(2m/D)^{u/2}=1-\delta u/(2D)+O_T(D^{-2})$.
These are additive expansions even at a zero of $G$.
Put
\[
 A(t)=D^{(1-t)/2}(P_\C(t)-Q_D(t)),\qquad
 L_\lambda(t)=e^{\lambda(t-1)},\qquad \lambda=\tfrac12\log D .
\]
By \eqref{add}, $A(t)=O_T((1+p)^2/D)$ on every fixed disc.
Cauchy's estimates with $T>r$ give the same bound for $\|A\|_r$
with a constant depending on $r$. Since $P_\C-Q_D=L_\lambda A$
and $\|L_\lambda\|_r=D^{(r-1)/2}$, submultiplicativity gives
\eqref{weighted}.

For $r>1$, put $t=rv$ and write
$A(rv)=A(r)+(v-1)R_r(v)$. Cauchy's estimate on a larger disc
gives $\|R_r\|_1=O_r(S/D)$. For any $h>0$, coefficient extraction
gives
\[
 \|(v-1)L_h(v)\|_1=\E|N/h-1|\le h^{-1/2},
 \qquad N\sim{\rm Poisson}(h).
\]
Since $L_\lambda(rv)=D^{(r-1)/2}L_{r\lambda}(v)$,
\[
 D^{(1-r)/2}\|P_\C-Q_D\|_r=|A(r)|+O_r(S/(D\sqrt\lambda)).
\]
By \eqref{first}, $DA(r)/p^2\to (r-1)G(r)/4$ if $p\to\infty$.

For $r=1$ put $\mathcal R_1=-u^2/8-\delta u/2$. Equations
\eqref{add} and \eqref{first} give on every fixed disc
\[
 DA(t)=G(t)(C_1-\mathcal R_1)+O_T(S^2/D),\qquad
 C_1-\mathcal R_1=Bu+b_2u^2+O_T(S|u|^3).
\]
Indeed the cubic remainder in the second identity is exactly
$(y/2+3x^2/4)u^3$. After multiplication by $L_\lambda$ the first error has norm
$O(S^2/D)$ by Cauchy's estimate. The coefficient of $u^2$ in
$G(C_1-\mathcal R_1)$ is $b_2+G'(1)B$. The analytic remainder after
division by $u^3$ has norm $O(S)$ by the same estimate on a
circle of radius greater than one. For $N$ Poisson of mean $\lambda$,
put $\mathsf c_j(k)=j!\,[z^j]e^{-z}(1+z/\lambda)^k$. The coefficient
of $t^k$ in $u^jL_\lambda$ is $\PP(N=k)\mathsf c_j(k)$. Since
\[
 \E\left[e^{-z-w}(1+z/\lambda)^N(1+w/\lambda)^N\right]
 =e^{zw/\lambda},
\]
comparison of coefficients gives
$\E \mathsf c_j(N)^2=j!/\lambda^j$, the Charlier norm
\cite[(2.5)]{ZH}. Hence $\|u^jL_\lambda\|_1\le\sqrt{j!/\lambda^j}$.
Consequently
\[
 \left|D\|P_\C-Q_D\|_1-\|(Bu+b_2u^2)L_\lambda\|_1\right|
 \ll |B|/\lambda+S/\lambda^{3/2}+S^2/D .
\]
Set $H_\lambda=|B|+|b_2|/\sqrt\lambda$. For $\lambda\ge1$,
Lemma~\ref{separate} gives $H_\lambda\asymp |B|+S/\sqrt\lambda$.
Dividing the error bound by $H_\lambda/\sqrt\lambda$ gives
$O(\lambda^{-1/2}+S\lambda/D)=O(\lambda^{-1/2})$, since
$S=D^{o(1)}$. This estimate holds even when $B$ tends to zero.

For $N\sim{\rm Poisson}(\lambda)$ write
$X_\lambda=(N-\lambda)/\sqrt\lambda$. Taking coefficients gives
the exact identity
\[
 \sqrt\lambda\|(Bu+b_2u^2)L_\lambda\|_1
 =\E\left|BX_\lambda+
       \frac{b_2}{\sqrt\lambda}(X_\lambda^2-N/\lambda)\right|.
\]
We need a normal approximation uniform in the two coefficients.
Write $h=\lambda^{-1/2}$, $(a,b)=(B,hb_2)/H_\lambda$ and
$f(x)=|ax+b(x^2-1)|$. After division by $H_\lambda$, replacing
$N/\lambda$ by one costs at most $\E|N/\lambda-1|\le h$.
We show that
\[
 \E f(X_\lambda)=\E f(X)+O(h),\qquad |a|+|b|=1 .
\]
Let $\phi$ denote the standard normal density, $x_k=h(k-\lambda)$
and $R_\lambda=\lambda^{1/8}$. For $|x_k|\le R_\lambda$, Stirling's
formula with $k=\lambda(1+hx_k)$ gives
\[
\begin{aligned}
 \log\frac{\PP(N=k)}{h\phi(x_k)}
 &=-\lambda\big((1+hx_k)\log(1+hx_k)-hx_k\big)+\frac{x_k^2}2\\
 &\quad-\frac12\log(1+hx_k)+O(\lambda^{-1})
 =O\big(h(1+|x_k|^3)\big).
\end{aligned}
\]
Since $hR_\lambda^3=o(1)$, exponentiation gives the same bound
for the relative error. Its contribution to the expectation is
$O(h)$, as $h\sum_k(1+|x_k|^5)\phi(x_k)$ is bounded.
For the tails use $f(x)\le 2(1+x^2)$ and
$\E X_\lambda^6=15+25/\lambda+1/\lambda^2$, obtained by expanding
$\exp(\lambda(e^{hs}-1-hs))$ at $s=0$. For both laws the part
outside the interval is $O(R_\lambda^{-4})=O(h)$.

Let $g_\lambda=f\phi\,\one_{[-R_\lambda,R_\lambda]}$.
Its variation is uniformly bounded. Away from the roots in the
interior, $|(f\phi)'(x)|\le C(1+|x|^3)\phi(x)$, and only the
endpoints can contribute jumps. Comparing the integral on each
$[x_k,x_k+h]$ with its left rectangle gives
\[
 \left|h\sum_{k\in\mathbb Z}g_\lambda(x_k)
             -\int_{\mathbb R}g_\lambda(x)\dd x\right|
 \le h\,\operatorname{Var}_{\mathbb R}(g_\lambda)=O(h).
\]
For large $\lambda$ the summands with $k<0$ vanish. The estimate
is independent of the lattice shift and of the locations of the roots.

By symmetry and $(|v+w|+|v-w|)/2=\max(|v|,|w|)$,
\[
 \E f(X)=\E\max\{|aX|,|b(X^2-1)|\}
 \ge \tfrac12\min\{\E|X|,\E|X^2-1|\}=\frac1{\sqrt{2\pi}}
\]
when $|a|+|b|=1$. Indeed $\E|X|=2\phi(0)$ and integrating
$(x\phi(x))'=(1-x^2)\phi(x)$ gives $\E|X^2-1|=4\phi(1)$.
Thus the normalized error is also $O(h)$ in relative
terms. Restoring $H_\lambda$ gives \eqref{norm}. Lemma~\ref{separate}
gives \eqref{rates}, and $\E|X|=\sqrt{2/\pi}$ gives the equivalent
for $p\to\infty$.
\end{proof}

\subsection{Signatures approaching cancellation}
The expectation in \eqref{norm} can be evaluated without numerical
integration. Put $a=|B|$, $b=|b_2|/\sqrt\lambda$ and retain
the notation $\phi$ for the standard normal density. Symmetry allows both coefficients
to be taken nonnegative. For $b>0$ put
$\xi=2b/(\sqrt{a^2+4b^2}+a)$. Then
\[
 \E|aX+b(X^2-1)|
   =2b\left(\frac{\phi(\xi)}{\xi}+\xi\phi(1/\xi)\right).
\]
Indeed the roots are $-1/\xi,\xi$, the polynomial has mean zero,
and $-(a+bx)\phi(x)$ is an antiderivative of its product with
$\phi(x)$. Integrate between the roots and use $a+b\xi=b/\xi$
and $a-b/\xi=-b\xi$. For $b=0$ the expectation is $a\sqrt{2/\pi}$.

For $p=y=0$ and $x=2/3$ we have $B=13/12$, so the norm is
asymptotic to $13/(6D\sqrt{\pi\log D})$. For bounded $p$,
\eqref{rates} shows that order $1/(D\log D)$ is attained
precisely when $B=O(1/\sqrt{\log D})$.

For each of the four pairs in Lemma~\ref{separate}, let $M$ be
the integer nearest to $(2g-1+p)x_0/(1-x_0)$ among those with
$M\equiv\delta+1-p\pmod2$. Take
\[
 \mu=(1^M,\,4g-4+p-M,\,-1^p).
\]
The remaining zero has order greater than two for large $g$
because $x_0<2/3$. Now $D=2g-1+p+M$, $x=x_0+O(1/D)$
and $y=0$. The congruence gives $D\bmod 2=\delta$. For large
$g$ these signatures have non-hyperelliptic components by
\cite[Lemma~8.1]{A}. Thus $B=O(1/D)$ and $b_2$ tends to a nonzero
number $b_*$. Since $\E|X^2-1|=4/\sqrt{2\pi e}$, we get
\[
 \|P_\C-Q_D\|_1\sim\frac{8|b_*|}{D\log D\sqrt{2\pi e}}.
\]

\section{The probability of several singular leaves}\label{sec:restore}
We prove Theorem~\ref{th:orbits}. We continue to use $I$, with
its lattice factor two. Until the last step we work with reciprocal
stabilizer weights on the full stratum.

\subsection{Fixing an orbit}
Section~\ref{sec:orbits} reduces the numerator for $B_h$, up to
$O(n^{-1/2-11/10+o(1)})$, to typical diagrams with $t_1<L^{110}$,
$t_0=b\le3$ and $b-q=1$. Here $2b$ is the size of the orbit
and $q$ the number of its nontrivial $\sigma$-cycles. No second
orbit of size at most $n/2$ is possible under these restrictions.
Such an orbit would also have size at most $4C\Lambda$ and would supply an
additional edge counted by $t_0$. Thus we may sum over orbit
choices without multiplicity.

Fix a set of singularities of type $\gamma=11,31,4$ or $33$
and a matching $\tau_0$ of their $2b$ germs. It is transitive
together with $\gamma$, since in the cases with two cycles
both have odd length. This specification has probability $1/\mathcal D_b$.
Over all choices these probabilities sum to $O((1+p)^2/n)$.

Write $c$ for the number of cycles of $\gamma\tau_0$, so $c\le3$
by Lemma~\ref{tab}. For a partial pairing $\rho$ with $j$ internal
pairs, list the $k=c-2j$ remaining cycles in a fixed order.
They require distinct outside partners, of lengths $l_1,\ldots,l_k$
at most $H$ by balance. For $k=0$ we sum over the single empty
list and take the event that some $l_i$ exceeds a cutoff to be empty.

\subsection{An integral independent of the completion}
For specified lengths $l_1,\ldots,l_k$ define
$J_{\tau_0,\rho}(\mathbf l)$ on the rows meeting the orbit.
Share the orbit edges, give all letters of the outside words
independent exponential lengths, and integrate exactly as for
$W_{\rm int}$, without a lattice factor. Use zero for a component
without a free end, rank failure or an empty positive cone.
This definition uses no information about the outside matching.

On a typical completion with $t_0=b$, these rows are precisely
$J_0$. All their outside letters attach to long rows, since any
further edge between short rows would increase $t_0$. The other
short equations use disjoint variables. We claim that here
\begin{equation}\label{replace}
 I=2\big(1+O(n^{-1/100})\big)J_{\tau_0,\rho}(\mathbf l)
          \prod_{i\notin J_0}U_i+O(\mathcal E_n).
\end{equation}
Indeed the long rows have their own pivots and form a connected
block by \cite[Section~6]{A}. Connectivity of the whole diagram
therefore amounts to attachment of each short component.
The long pivots reduce the rank test to the short equations.
A positive short solution scales into the box of side $R=L^{106}$,
where the long equations have a positive completion by \cite[Lemma~6.2]{A}. There is at least one long row since $K_0H=o(n)$.
These facts justify the zero cases of \eqref{replace}.

For a nonzero block use the triangular change of variables in
the proof of \cite[Lemma~6.3]{A}. Replace the perimeter factors on the long
rows by $m_i/2$ with the integrated error proved there.
The density in (6.3) then combines with these factors by (6.4)
to give the product of the long $U_i$, uniformly on the box up
to relative error $O(L^{1000}/\sqrt H)=O(n^{-1/100})$.
Inside the box the remaining short integral is a product over
the orbit block and the independent short rows.

We justify extending this product to the whole orthant. Apply
the first tail estimate of \cite[Lemma~6.3]{A} to the \emph{entire}
short system. On each short row use
$g_0(w_i)\le C_\eta m_i\exp(\eta w_i/m_i)$ for a fixed small $\eta$.
Writing $w_i$ as the average of the two perimeters gives an
exponent $\sum_e a_e\ell_e$ with
$0\le a_e\le\eta/2$ and $\sum_e a_e\le\eta K/2$.
On $\ell_f>R$ insert $\exp((\ell_f-R)/4)$. The resulting rates
$1-a_e-\one_{e=f}/4$ lie in $[1/2,2]$ and the product
of their reciprocals is $\exp(O(K))$. The short matrix is
integral of full row rank, so its Gram determinant is at least one.
By (5.3), summing over $f$ and including the long row factors
costs at most $n^{O(K_0)}\exp(-R/4)$. This is absorbed in
$\mathcal E_n$. The unrestricted short integral is exactly
$J_{\tau_0,\rho}(\mathbf l)$ times the remaining short $U_i$.
Only the full lattice contributes the index two. This proves
\eqref{replace}, including when the integral vanishes.

\subsection{Truncating the outside words}
We abbreviate $J_{\tau_0,\rho}(\mathbf l)$ to $J(\mathbf l)$.
For $z_0=7/5$ we have the uniform bound
\[
 \sum_{l_1,\ldots,l_k\ge1}\frac{J(\mathbf l)}{l_1\cdots l_k}
                  z_0^{\sum_i l_i}\ll1.
\]
To see this, first fix the orbit lengths on the internal slice.
On each row facing out, solve the equation for one outside letter
with absolute Jacobian one. The other outside letters form an
open simplex of volume $s^{l-1}/(l-1)!$ at perimeter $s>0$,
with value one for $l=1$. Thus the sum for this row is
\[
 g_0(s)e^{-s}\sum_{l\ge1}\frac{z_0^l s^{l-1}}{l!}
 =\Psi_{z_0}(s)\le z_0\exp((z_0-1)s)
\]
by \eqref{partner} and $1-e^{-z_0s}\le z_0(1-e^{-s})$.
All exterior perimeters together use each orbit length at most
twice. The remaining exponential rate on the internal slice is
at least $1-2(z_0-1)=1/5$. The other factors grow at most
polynomially and only finitely many internal slices occur.
Nonnegativity justifies the interchange of sums and integrals.
For $k=0$ all orbit rows are internal, so the block has no free
end and contributes zero.

Set $B_0=\lfloor(\log n)/30\rfloor$. For an upper bound on the
model sum with some $l_i>B_0$, retain the cycle cutoff and
$l_i\le H$ and drop the other restrictions by positivity.
Condition only on the orbit pairs and apply the type bound
$3/z_\lambda$ of \cite[Lemma~4.1]{A} before removing the cycle
cutoff. Selecting the ordered partners in the cycle index gives
at most a constant times
\[
 \sum_{\substack{1\le l_i\le H\\\max l_i>B_0}}
 \frac{J(\mathbf l)}{\prod_i l_i}\,
 F_{n-2b-\sum_i l_i}
 \ll n^{-1/2}z_0^{-B_0}.
\]
Here $k\le3$ and $3H=o(n)$. Without the tail condition the
bound is $O(n^{-1/2})$. Since $\log(7/5)/30>1/100$, summing
over specifications shows that the truncation and the relative
error of \eqref{replace} together cost
$O((1+p)^2 n^{-3/2-1/100})$ before normalization.

\lead{Removing the restrictions}
Keep $l_i\le B_0$ and the cutoff of $2K_0$ cycles. For every
completion of the prescribed orbit pairs and every pairing of
the words, use the auxiliary weight
\[
 2J_{\tau_0,\rho}(\mathbf l)
 \prod_{i:\,\text{row }i\text{ disjoint from }U}U_i ,
\]
where $U$ is the orbit and $\rho$ is induced by the word pairing.
This definition also applies when the rows meeting $U$ fail
to coincide with $J_0$.

The block integral is bounded independently of $\mathbf l$.
Indeed $e^{-s}s^{l-1}/(l-1)!\le1$ and $g_0(s)\le 1+s$.
The remaining orbit variables run over a finite list of slices
with exponential decay. For $1\le j\le6$, the term of index two
in the zeta sum gives $U(j,l)\gg2^{-l}$. Internal row factors
belong to a finite set of positive values. Thus the auxiliary
weight is $O(2^{3B_0}\mathcal U)$, since $k\le3$.

For a fixed diagram, the set of germs in the orbit determines
$\tau_0$, $\rho$ and the ordered partners. The multiplicity is
therefore $O(n^6)$, harmless for atypical diagrams and for the
tail $t_1\ge L^{110}$ by \cite[Lemma~5.4]{A} and the proof of (7.2).
Otherwise the candidate germs are endpoints of the $t_0$ edges,
giving multiplicity $O((2t_0)^6)=n^{o(1)}$ whenever a candidate
exists. Each candidate forces $t_0\ge b$. If $t_0>b$, let $q_{\rm all}$
count directed cycles of length at least three in the entire
exposure. Splitting the arrows at the orbit as in
Section~\ref{sec:expo} gives
$t_0-q_{\rm all}\ge\lceil b/3\rceil+\lceil(t_0-b)/3\rceil\ge2$.
The same estimate for $\mathcal U$ therefore applies. The added unnormalized sum is
\[
 O\big(2^{3B_0} n^{-1/2-11/10+o(1)}\big)
 =O(n^{-3/2-1/100}),
\]
since $1/10-(\log 2)/10>1/100$. We retain the cutoff of
$2K_0$ cycles until the change of measure.

\subsection{The outside partners}
After extension we condition only on the prescribed internal
matching. The remaining matching is uniform on $n-2b$ letters.
We multiply each summand by the indicator that the combined
cycle count is at most $2K_0$. In particular the type probabilities
below have their original normalization. For each residual cycle type $\lambda$ within the
cutoff and capable of completing the pairing, \cite[Lemma~4.1]{A} gives weight
$(2+O(n^{-1/20}))/z_\lambda$.
Indeed, let $c$ be the total number of cycles of $\gamma\tau_0$,
including those paired internally. Then $\ell(\lambda)+c$ must
be even. Equivalently, $\ell(\lambda)+k$ is even since
$c-k$ is twice the number of internal pairs. Since the remaining size is even,
the residual sign is $(-1)^{\ell(\lambda)}=(-1)^c$, as required
by the even sign of $\beta$. The restricted $\sigma$ has at most $p$ fixed
points and no two-cycles.

If $r_d$ residual cycles have length $d$ and $a_d$ of the ordered
partners have this length, there are $r_d!/(r_d-a_d)!$ choices.
In the cycle index these leave $d^{-a_d}$ times the divisor
for the unselected cycles. Thus the partner factor is
$\prod_i l_i^{-1}$ even for equal lengths. The remaining cycles
must pair among themselves, which already enforces the sign
condition above.

After replacing the type weights by $2/z_\lambda$, factor out
the two. With $M=n-2b-\sum_i l_i$ the total weight of the
untouched pairings lost to the cutoff is bounded by
\[
 2^{-K_0+(c+k)/2}F_M(2).
\]
Indeed a pairing with $r$ untouched rows is lost only when
$2r+c+k>2K_0$. Since $M=n-O(1+B_0)$, (3.8) bounds $F_M(2)$,
and we may remove the cutoff at a cost smaller than every fixed
inverse power, using the uniform partner sum above. These rows contribute
\[
 \frac{F_{n-2b-\sum_i l_i}}{F_n}=1+O((1+B_0)/n)
\]
after division by $F_n$. The denominator of the probability is
$4F_n(1+O(n^{-1/100}))$ by \cite[Proposition~3.1]{A} and (8.1).
The lattice index and the residual sign contribute a factor
of two each, cancelling the four. All the resulting relative errors are
$O(n^{-1/100})$.

Restoring the omitted lengths costs $O(z_0^{-B_0})$ in the
partner sum. Each exterior row has an outside word and hence a
free end. An internal component attaches to such a row exactly
when it has a free end in the definition of $W_{\rm int}$.
Otherwise it is closed under both conventions. In the attached
case the internal equations are independent, and the exterior
equations have separate outside pivots. A positive solution of
the internal equations extends by choosing the unused orbit lengths
positive and splitting each exterior perimeter $s$ into $l$ parts
of length $s/l$. Conversely every positive block solution
restricts to a positive internal solution.

The simplex calculation above now gives $\Psi_1(s)=1$ for each
exterior word. Unused orbit lengths integrate to one, each with
its own exponential density. Thus
\[
 \sum_{\mathbf l\ge1}
 \frac{J_{\tau_0,\rho}(\mathbf l)}{\prod_i l_i}
 = W_{\rm int}(\gamma,\tau_0,\rho).
\]
After summing over $\tau_0,\rho$, the main term for a given set
of singularities is $T_\gamma(1,1)/\mathcal D_b$. All errors
together are $O((1+p)^2 n^{-1-1/100})$ in probability.
For types $11$, $31$, $4$ and $33$ the respective counts of such
sets are $\binom p2$, $pN_1$, $N_2$ and $\binom{N_1}2$.
Lemma~\ref{tab} now gives \eqref{small} on the full stratum with
reciprocal stabilizer weights. By Sections~\ref{sec:measure}
and~\ref{sec:orbits}, for $g\ge5$ the probability on the
non-hyperelliptic component differs by at most $\epsilon$,
and ordinary counting on the full stratum differs from that
component by at most $n\epsilon$. Both errors are negligible.

For either counting convention let $w_i$ be the limiting component
weights and $q_i$ the corresponding horizontal probabilities.
Since $q_h=\sum_i w_i q_i$, componentwise independence gives
\[
 \PP(B_h\cup B_v)
 =\sum_i w_i(2q_i-q_i^2)
 =2q_h-q_h^2-\operatorname{Var}_w(q_i).
\]
For $g\ge5$ the variance is at most the hyperelliptic fraction,
by bounding it by the mean squared deviation from the
non-hyperelliptic probability.

\section{Zeros near negative even integers}\label{sec:zeros}
Here $m$ is a fixed positive integer, independent of $D$.
Fix $0<\rho<1$.
Taking $T>2m+1$ and increasing $J$ in \eqref{add} gives
$M_D(-2m)=O_{m,A}(D^{-A})$ for every fixed $A>0$. Indeed
all displayed terms contain $G(-2m)=0$ and for fixed $J>A$
the additive error is $D^{-J-1+o(1)}$.
Also $P_\C(-2m)=D^{-m-1/2}M_D(-2m)$.
On $|t+2m|=\rho$ the function $G$ is bounded away from zero,
so Rouch\'e's theorem gives exactly one zero of $M_D$ in the
disc for large $g$, counted with multiplicity. It is real by
conjugation and simple. Write $\xi_D$ for this zero. Since we may decrease $\rho$,
$\xi_D\to-2m$ uniformly over the signatures. We have
$G'(-2m)=(-1)^m m!\sqrt\pi/2$. On a sufficiently small fixed real
interval about $-2m$, Cauchy's estimate gives uniform convergence
of $M_D'$ to $G'$, hence $|M_D'|\ge |G'(-2m)|/2$ for large $g$.
As $P_\C$ and $M_D$ have the same zeros, the real mean value
theorem gives
\[
 \xi_D=-2m+O_{m,A}(D^{-A})\qquad\text{for every fixed }A>0 .
\]
This estimate does not assert exact vanishing at finite genus.

\lead{A finite check at $-2$}
The stratum $\mathcal Q_3(8)$ is connected
\cite[Lemma~A.1]{Lan}. Let $\mathcal I_k$ be the sum of $\W=I/2$ over matchings
and pairings with $K=k$, with $\sigma$ a fixed ten-cycle. Thus $\mathcal I_k=945[t^k]Z_\sigma(t)$. A finite
calculation gives
\[
 \mathcal I_1=35\zeta(5)>36.29,\qquad
 \mathcal I_2<25.901,\qquad \mathcal I_3>4.566 .
\]
Multiplication of a ten-cycle by five transpositions gives
at most six cycles, so $k\le3$. Consequently
\[
 -2\mathcal I_1+4\mathcal I_2-8\mathcal I_3
 <-2(36.29)+4(25.901)-8(4.566)=-5.504.
\]
Dividing by the positive sum $\sum_k\mathcal I_k$ gives
$P_\C(-2)<0$.

Here are details for reproducing the check. Run through the $945$
matchings and all pairings of the cycles of $\sigma\alpha$.
The row graph is automatically connected. The letters in any
component form a nonempty set invariant under $\alpha$ and
$\beta$, hence under the ten-cycle $\sigma=\beta\alpha$.
Full rank and strict positivity leave $50,80,25$ diagrams for
$k=1,2,3$, respectively. In one row, if there are $b,c$ edges
internal to the respective sides and the rest cross, the contribution to $\mathcal I_1$
is $4\binom{b+c-2}{b-1}\zeta(5)/2^{b+c}$ for $bc>0$ by integrating
over the common sum of the two groups of internal lengths.
This is also the one-cylinder formula of \cite[Proposition~2.3]{DGZZone}
in the normalization of (2.7), as seen by putting $D=5$ in the
calculation immediately before (2.7) in \cite{A}.
For $k\ge2$ the extreme rays of the nonnegative kernel have
minimal dependent supports of size at most $k+1$. Indeed on the
support of an extreme ray the nullity is one, since an independent
null vector allows a small perturbation in both directions.
Conversely, on a support with nullity one, a strictly positive
generator spans an extreme ray. Thus for each subset of at most
$k+1$ columns retain it exactly when the restricted kernel is a
line with a generator of one strict sign. Normalize each ray to
coordinate sum one. The slice by this normalization is a compact
polytope. Its vertices are the normalized rays, so a strictly
positive solution exists exactly when their supports cover all
five coordinates. In each surviving case with $k\ge2$ the ray matrix
$V$ has $5-k$ columns. For pivot columns $J$ of the constraint
matrix $A$, the change of variables to the positive orthant has
coarea factor $|\det V_{J^c}|/|\det A_J|$, where $V_{J^c}$ retains
the nonpivot rows. Equivalently the square of the factor is
$\det(V^{\mathsf T}V)/\det(AA^{\mathsf T})$, by Euclidean
change of measure on the kernel.

A ray gives a width vector of sum one. For $k=2$ we list its first
entry. For $k=3$ put
\[
 a=(0,0,1),\quad b=(0,\tfrac12,\tfrac12),\quad
 c=(\tfrac14,\tfrac14,\tfrac12),\quad d=(\tfrac13,\tfrac13,\tfrac13).
\]
We group the coarea factors by ray permutations and simultaneous row permutations.
\[
\begin{array}{cc@{\qquad\qquad}cc}
\toprule
 k=2&\text{sum}& k=3&\text{sum}\\
\midrule
 (0,0,1/3)     &5/2  &(a,c)&5/8\\
 (0,1/3,1/3)   &5/9  &(b,c)&5/8\\
 (0,1/3,1/2)   &5/3  &(b,d)&5/12\\
 (0,1/2,1/2)   &5/8  &(c,d)&5/24\\
 (1/3,1/3,1/2) &5/18 &&\\
 (1/3,1/2,1/2) &5/8  &&\\
 (1/2,1/2,1/2) &5/16 &&\\
\bottomrule
\end{array}
\]
Since $\sum_e\ell_e=\sum_i w_i$, the integrand after the change
of variables is the product of $w_i/(e^{w_i}-1)$. For $w>0$ use
\[
 f_{12}(w)=\sum_{h=1}^{12} w e^{-hw}
 \ \le\ \frac{w}{e^w-1}\ \le\ f_{12}(w)+e^{-12w}.
\]
The omitted tail is $e^{-12w}w/(e^w-1)$. Here is an explicit
rational sum for checking the bounds from the table. Let $u_{ij}$
be width $i$ on ray $j$, so $w_i=\sum_j u_{ij}x_j$ in ray
coordinates. In an upper bound take $h_i\in\{0,\ldots,12\}$,
where zero denotes the tail bound. In a lower bound omit zero.
Set $S=\{i:h_i>0\}$, $h'_i=h_i$ on $S$ and $h'_i=12$ elsewhere.
For each tuple sum over maps $\nu:S\to\{1,\ldots,5-k\}$ the values
\[
  \left(\prod_{i\in S}u_{i,\nu(i)}\right)
  \prod_{j=1}^{5-k}
   \frac{|\nu^{-1}(j)|!}
        {(\sum_i h'_i u_{ij})^{1+|\nu^{-1}(j)|}} .
\]
Expand the linear factors and integrate each monomial against the
exponentials. All rates are at least one since each ray has total
width one. The table then gives $\mathcal I_2<25.901$ and
$\mathcal I_3>4.566$. The first ten terms of $\zeta(5)$ suffice
for the bound on $\mathcal I_1$.

An independent normalization check is available from
\cite[Appendix~A, row $\mathcal Q(8)$]{GouVol}.
Since $\mathfrak a_5=3/8$ and the rotation divisor is ten, (2.6)
gives $\sum_k \mathcal I_k= (15/8)\operatorname{Vol}\mathcal Q_3(8)
=125\zeta(4)/2$. This value is not used for the sign test.

\linespread{1.01}\small\raggedright
\pdfbookmark[1]{References}{noterefs}

\end{document}